\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.08in]{geometry}
\usepackage{lmodern}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Möbius and Liouville on prime complements in arithmetic progressions},
  pdfauthor={Wren Aquila}}
\newtheorem{principal}{Theorem}

\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{definition}
\newtheorem{hypothesis}{Hypothesis}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Aff}{\mathcal A}
\newcommand{\var}{\varphi}

\newcommand{\cond}{\operatorname{cond}}
\DeclareMathOperator{\rad}{rad}

\title{M\"obius and Liouville on prime complements in arithmetic progressions}
\author{Wren Aquila}
\date{19 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For even \(N\), we bound signed sums of \(\mu(N-p)\log p\) and
\(\lambda(N-p)\log p\) on every subset of squarefree moduli
\(k\le N^\theta\) coprime to \(N\), for fixed \(\theta<1\).
Each source prime lies in the class \(N\bmod k\), with a further
small residue class and endpoint chosen for each \(k\).
Under a zero-free half-plane, and with a bilinear estimate of
Karalis and Cleveland, the dyadic bound saves \((\log N)^c\) for
every \(c<1/2\). It gives odd
parity in proportion \(1/2+O((\log N)^{-c})\) among squarefree
complements with least factor above \(\exp((\log N)^t)\), for
\(t\ge0\) and \(0<c<1/2-t\). Two unconditional prime-free sequences quantify
the information in the marked factors. A separate unconditional
construction has dyadic errors \(O(\mathfrak S(N)N/\log^2 N)\), the
scale of a Goldbach forcing criterion, and reaches that scale under a
comparison hypothesis.
\end{abstract}
\section{Prime complements and the main results}\label{sec:main}
Write \(L=\log N\), with \(N\) an even integer tending to infinity. The
prime \(p\) is the source and \(n=N-p\) its complement. We use
\(\mu^2\) for the squarefree indicator and \(\lambda(n)=(-1)^{\Omega(n)}\).
Fix \(0<\theta<1\) and \(C>0\). For each squarefree \(k\le N^\theta\)
with \((k,N)=1\), choose a reduced residue \(a_k\bmod q_k\), where
\(1\le q_k\le L^C\). Put \(m_k=[k,q_k]\) and
\(\epsilon_k=\ind_{a_k\equiv N\bmod(k,q_k)}\). For \(f=\mu,\lambda\), put
\[
 T_k(y)=\sum_{\substack{p\le y\\ k\mid N-p\\p\equiv a_k\ (q_k)}}
             f(N-p)\log p,\qquad
 U_f(y)=\sum_{p\le y}f(N-p)\log p,\qquad 0\le y<N .
\]
Write \(U_f(y;q,a)\) when the latter sum is restricted to \(p\equiv a\bmod q\).

\begin{principal}\label{th:A}
Assume \(\mathrm{QRH}(7/8)\) and fix \(0<c<1/2\). For every subset
\(\Dcal\) of the eligible \(k\) and every fixed \(A>0\), one has
\begin{equation}\label{eq:J}
 \sum_{k\in\Dcal}\max_{0\le y<N}|T_k(y)|
 \ll_{A,C,c,\theta} NL^{-c}\sum_{k\in\Dcal}\frac{\epsilon_k}{\var(m_k)}
                    +NL^{-A}.
 \tag{J}
\end{equation}
The same bound holds if either of these means is subtracted
from \(T_k(y)\) inside the absolute value,
\[
 \frac{\epsilon_k}{\var(m_k)}U_f(y),\qquad
 \frac{\epsilon_k\var(q_k)}{\var(m_k)}U_f(y;q_k,a_k).
\]
\end{principal}

Here \(\mathrm{QRH}(7/8)\) is the zero-free half-plane \(\Re s>7/8\)
for Dirichlet \(L\)-functions, including the Riemann zeta function,
with the usual pole of a principal character. We use this statement as
a hypothesis, in the formulation of \cite[\S2.1]{side} and
\cite[Theorem 1.1]{qrh}. Alp\"oge announced a proof, formalised in Lean,
of the Riemann hypothesis for Dirichlet \(L\)-functions \cite{alpoge}.
The analytic estimates use the stated \(7/8\) half-plane.
Constants and starting heights can depend on the fixed exponents
and need not be effective.

The square in the proof, Lemma~\ref{lem:square}, is obtained by
one of two routes.
\begin{enumerate}
\item[(I)] Assume H2\(^{\prime}\) of \cite[\S1]{guo} together with
\(\mathrm{QRH}(7/8)\). Here H2\(^{\prime}\) asserts that the arguments
of L\"u, Wang and Wu in Sections~4.2--4.7, including the proofs of
Propositions~4.2--4.5, and in Appendix~A, (A.2)--(A.4), are correct
as written in version~1 \cite{lww}.
Sections~\ref{sec:reflect}--\ref{sec:majorI} then give the square
on the range \eqref{eq:checkedrange} without \cite{kcb}, and
\eqref{eq:J} follows for every \(0<c<1/10\).
Corollary~\ref{cor:par} below follows for \(t<1/5\) and
\(0<c<\min(1/10,1/5-t)\).
\item[(II)] Under \(\mathrm{QRH}(7/8)\) alone,
Section~\ref{sec:kcsquare} takes the square from the bilinear
estimate of Karalis and Cleveland \cite[Proposition~10.3(i)]{kcb}.
For our bands and coefficients, their character-sum hypotheses
follow from a zero-free half-plane \(\Re s>\beta_0\) for a fixed
\(\beta_0<1\), which \(\mathrm{QRH}(7/8)\) supplies. This route
gives every \(0<c<1/2\), as stated in Theorem~\ref{th:A}.
\end{enumerate}
Route (I) gives less under a further hypothesis. We keep it because
it does not use \cite{kcb}. Neither route uses the affine determinant
argument of Guo \cite[v2]{guo}, and route (II) does not use
H2\(^{\prime}\).
Under a zero-free half-plane, or unconditionally for even \(N\) of
small radical, Karalis and Cleveland also prove the square bound
that Theorems~B and~D of \cite{side} take from Hypothesis~RE
\cite[\S12, Corollary~12.5]{kcb}.

For \(k=1\), choosing \(A>C+c+2\) gives \(NL^{-c}/\var(q)\)
in every reduced small class. Splitting at \(\sqrt N\) and applying partial summation to the
endpoint maximum gives \(O(\pi(N)L^{-c}/\var(q))\) without the
factor \(\log p\).
Bounds of this strength at \(k=1\), with every \(c<1/2\), also
appear in the work discussed below, under GRH in small classes and
on intervals, and for the full sum over \(p<N\) under a zero-free
half-plane alone or, without hypothesis, for \(N\) of small radical
or outside the multiples of a sparse set of integers.
For \(q_k=1\) a complete polynomial dyad has
\(\sum_{Q<k\le2Q}1/\var(k)\ll1\), so its error is \(O(NL^{-c})\).
The full initial range \(k\le\exp(L^b)\) costs \(O(NL^{b-c})\)
for \(0<b<c\). These consequences use
\(\sum_{k\le D}1/\var(k)\ll\log(2D)\), obtained from
\(k/\var(k)=\sum_{d\mid k}\mu^2(d)/\var(d)\). The same identity
gives the dyadic bound. The large-modulus residue in \eqref{eq:J}
is specified by the total \(N\).

Guo's affine argument covers progressions and rough values at a
growing shift, with error \(O(1/\sqrt{\log\log x})\) on his stated
scales under H1 and H2\(^{\prime}\) \cite[Theorems B and D]{guo}.
For the reflected shift Guo uses his class-lattice dictionary to deduce
\(\sum_{p<N}\mu(N-p)=o(\pi(N))\) as \(N\to\infty\) through even
integers under H2\(^{\prime}\) and H1\(^{\star}\), the latter supplied
by \(\mathrm{QRH}(7/8)\) \cite[Theorem G, \S\S3--5 and Appendix A,
Table~3]{guo}. In Sections~\ref{sec:classlattice}--\ref{sec:momentI}
we rederive the transfer under (I) independently of Guo's proof, using
the signed operator of L\"u, Wang and Wu \cite[\S4]{lww}.
In version 2 they remark that shifts
\(h_1\asymp x\) may be treated under the quasi-Riemann hypothesis
for Dirichlet \(L\)-functions \cite[version 2, Remark 3]{lww}.
Lichtman's occupancy partition treats a fixed shift. His Theorem 1.2,
which gives \(\sum_{p\le X}\mu(p+2)\ll_\varepsilon
\pi(X)(\log X)^{-1/2+\varepsilon}\), is stated without proof in
version 1 \cite{lichtman}.
Bansemer and Breyer assume a Type II hypothesis \(\mathrm{T1}(h)\),
which for \(h=-1\) is an intermediate bound in the proof of Lichtman's main proposition and which they derive for the other shifts from the same imported statements
\cite[\S1.1 and Appendix~B]{bbmain}. With the Bombieri--Vinogradov
theorem for \(\mu\), they show for each fixed \(h\ne0\) that
\(\Omega(p-h)\) is even for half of the primes \(h<p\le y\) with
\(p\equiv h\bmod d\), up to a relative error
\((\log y)^{-1/2+\varepsilon}\). This holds for fixed
\(0<\varepsilon\le1/5\), every \(y\ge d^{1/(1-\varepsilon)}\) and
every \(d\) coprime to \(h\) outside a sparse exceptional set
\cite[Theorem~1.6 and Corollary~1.7]{bbshift}.
At the reflected shift, under GRH for Dirichlet \(L\)-functions,
including \(\zeta\), Lin obtains
\(\sum_{p<N}f(N-p)\ll_\varepsilon\pi(N)L^{-1/2+\varepsilon}\) for
\(f=\mu,\lambda\) and all \(N\ge3\). For the sums restricted to
\(P^-(N-p)>\exp(L^{t})\), with fixed \(0<t<1/2\), he obtains the
saving \(L^{-(1/2-t)+\varepsilon}\) relative to \(\pi(N)L^{-t}\)
\cite[Theorems~1.2 and~1.3]{linrough}. Under the same hypothesis he
obtains these savings also for \(p\) in an interval of length \(H\)
and in a reduced class modulo \(r\), where \(Nr/H\) is at most a
fixed power of \(L\) \cite[Theorem~4]{linlocal}. With the half-plane
\(\Re s>7/8\) of \cite{qrh} as the only zero input, Lin states
\(\sum_{p<N}f(N-p)\ll_c NL^{-1-c}\) for every \(0<c<1/2\) and all
large \(N\) \cite[Theorem~2]{linqrc}. Theorem~1.3 of \cite{vv} states
the bound \(\pi(N)L^{-1/2+\varepsilon}\) for both signs at all large
even \(N\) if no Dirichlet \(L\)-function vanishes on
\(\Re s>1-\theta_0\), for a fixed \(0<\theta_0\le1/2\), and without
hypothesis when \(\rad(N)\) is bounded. Karalis and Cleveland obtain
this bound for both signs and all \(N\ge3\) if no Dirichlet
\(L\)-function vanishes on \(\Re s>\beta_0\), for a fixed
\(\beta_0<1\) \cite[version~4, Theorem~1.6]{kc}. Without hypothesis
they obtain it when \(\rad(N)\) is at most a fixed power of \(L\)
\cite[Theorem~1.8]{kc}. They also obtain it, for each large \(X\),
at every \(N\in[X,2X]\) divisible by no element of a set of at most
\((\log X)^{Q_0}\) integers, each larger than a prescribed fixed
power of \(\log X\), where \(Q_0\) is an absolute constant
\cite[Theorem~1.18]{kc}.
Related work on prime complements gives a conditional count when
the cofactor of a band product is prime and a short prime
polynomial estimate under the zero-free hypothesis
\cite[Theorem B and Lemma 3.10]{side}. The exponent in
\eqref{eq:J} is independent of the requested absolute precision.
Its proof selects the marking bands at each height and counts
the prime complements left over in each individual progression.

\begin{corollary}\label{cor:par}
Let \(z=\exp(L^t)\), \(t\ge0\) fixed. Among primes \(p<N\) for
which \(N-p\) is squarefree and \(P^-(N-p)>z\), the proportion for
which \(N-p\) has an odd number of prime factors is
\(1/2+O_{c,t}(L^{-c})\). Under \(\mathrm{QRH}(7/8)\) take \(t<1/2\) and
\(0<c<1/2-t\). Here \(P^-(1)=\infty\).
\end{corollary}

Under GRH for Dirichlet \(L\)-functions, Lin bounds the signed
numerator, the sum of \(\mu(N-p)\) over the primes \(p<N\) for which
\(P^-(N-p)>z\), with the saving \(L^{-(1/2-t)+\varepsilon}\) relative to
\(\pi(N)L^{-t}\) for \(0<t<1/2\) \cite[Theorem~1.3(1)]{linrough}, which
with the count \eqref{eq:roughmass} used in the proof of
Corollary~\ref{cor:par} gives the same proportion for every
\(0<c<1/2-t\), and at \(t=0\) the bounds for the full sum over
\(p<N\) cited above give it for every \(0<c<1/2\) under a zero-free
half-plane alone \cite[Theorem~1.6]{kc}, \cite[Theorem~1.3]{vv},
\cite[Theorem~2]{linqrc}.

The other main result concerns arrays \(a=(a_{N,n})_{1\le n<N}\)
of nonnegative real weights. A row is prime-free if \(a_{N,p}=0\)
for every prime \(p<N\). A cap \(H\) means \(0\le a_{N,n}\le H b_{N,n}\)
for the specified baseline \(b\). With \(\sum^*\) restricted to
squarefree \(k\) coprime to \(N\), define
\[
 A_{f,k}(I)=\sum_{\substack{n\in I\\k\mid n}}a_{N,n}f(n),\quad
 E_f(Q)=\sum_{Q<k\le2Q}^{*}\max_I
   \left|A_{f,k}(I)-\frac{A_{f,1}(I)}{\var(k)}\right|.
\]
Intervals are contained in \([1,N)\). On full polynomial dyads
\(N^\alpha\le Q\le N^\theta\) the exponents \(0<\alpha\le\theta<1\)
are fixed. Upper estimates allow clipping at the upper limit. Write
\(S=\Sg(N)\) for the binary Goldbach singular series given in
\eqref{eq:baseline} below. By ordinary divisor data at level \(D\)
we mean
\begin{equation}\label{eq:ordinary}
 \sum_{d\le D}\tau(d)^B\max_I
 \left|\sum_{n\in I,\,d\mid n}(a_{N,n}-b_{N,n})\right|
       \ll_{A,B} NL^{-A}\qquad(A,B>0).
\end{equation}

\begin{principal}\label{th:B}
The following bounds hold for rows on prime complements.
\begin{enumerate}
\item[(i)] There is a prime-free row of cap two over the presieve
\eqref{eq:simple}. It has ordinary divisor data at every fixed level
\(N^\theta,\ \theta<1\), and agrees with that presieve to every
logarithmic precision on the unit-weight marked sums
\eqref{eq:marktest}. For both signs \(f\), on every reflected class
\(k\mid n\) the full-interval raw absolute sum is
\((N/k)L^{-1/2+o(1)}\), uniformly for the eligible \(k\le N^\theta\).
On every complete polynomial dyad \(E_f(Q)=NL^{-1/2+o(1)}\).
For a fixed marking window of log-log width \(w=u_1-u_0\), the
corresponding exponents are \(-w+o(1)\).
\item[(ii)] Over the baseline \eqref{eq:baseline}, for each fixed
\(1/2\le s<1\) there is a prime-free row of cap two with
\eqref{eq:ordinary} at every fixed level \(N^\theta,\ \theta<1\).
Its signed scalar \(A_{f,1}(I)\) is \(O_A(NL^{-A})\), uniformly in
\(I\). On every full polynomial dyad the sums of raw and centred
absolute errors are both \(\asymp NL^{-2s}\), already at the common
full endpoint. The upper bounds allow independent interval maxima
and hold on all dyads up to \(N^\theta\).
The row satisfies the upper bounds in \eqref{eq:J} for both signs.
\item[(iii)] There is a
prime-free row \(a\le4b\) over \eqref{eq:baseline}, with ordinary
data at \(N^{1/2}\), negligible signed scalar, and
\(E_f(Q)\ll_\theta SN/L^2\) on all dyads through \(N^\theta\) for
each \(\theta<1\). If Hypothesis~\ref{hyp:prof} holds for
this row, the total centred M\"obius error at the comparison cutoff
is \(\asymp SN/L\). Conversely, for the prime row assume
Hypothesis~\ref{hyp:prof}, ordinary prime distribution and global
signed cancellation. Uniform
\(o(SN/L^2)\) on every dyad through that cutoff forces a positive
lower proportion of the predicted Goldbach count.
\end{enumerate}
Parts (i) and (ii) and the first sentence of (iii) are unconditional.
\end{principal}

The Liouville perturbations localize Selberg's parity example
\(a_n=1+\lambda(n)\) \cite{selberg,fm}. Bombieri relates sharp
bounds for weighted sums to the remaining freedom in the prime sum
and uses this very sequence \cite[pp.~244, 269]{bombieri}. Ford constructs sequences for the
asymptotic sieve \cite{ford}. The rows here belong to the
prime-free sequence constructions studied by Ford and Maynard
\cite{fm}.
The first perturbs even the marked values and cancels when the
marking primes are summed. The second agrees pointwise with its
baseline on composite complements having a small prime factor. The third
counts both the rough moduli and their rough multiples. These are
statements about which statistics of a nonnegative row determine
parity.
Section~\ref{sec:singleN} sets these estimates beside several conditional
statements on representing every sufficiently large even integer as a sum
of two primes.
\section{The square for marked primes}\label{sec:square}
A source dyad \((x,2x]\) has \(X=MP\asymp x\) on each retained
rectangle. Under (I) we use the square only for
\begin{equation}\label{eq:checkedrange}
  X=O(N),\qquad N/X\le 2L^{c_0},\qquad 0<c_0<1/10 .
\end{equation}
Under (II) we allow \(N/X\ll L^{B_{\rm mesh}}\) for a fixed
\(B_{\rm mesh}>0\). Use \(l=\log x\) in (I) and \(l=L\) in (II).
In both cases \(l=L+O(\log L)\). For fixed \(s_1<\cdots<s_K\) use bands
\[
 {\cal P}_i=\{r\nmid N:\ r\text{ prime},\
                \exp(l^{s_i})<r\le\exp(2l^{s_i})\}.
\]
Write \(V_i=\sum_{{\cal P}_i}1/r\) and let \(\Aff\) be the products
of one prime from each band. Puncturing at divisors of \(N\) deletes
at most \(O(L\exp(-l^{s_1}))\) in reciprocal mass. Thus
\(V_i=\log 2+o(1)\).

\begin{lemma}[The reflected square]\label{lem:square}
Fix the desired precision \(D\), the height bounds for smooth Mellin
phases and \(q\le L^C\). In each of the following open strips one
can first choose \(K\), then take any fixed separated vector of \(K\)
exponents in the strip. On every retained Vaughan rectangle
\(m\asymp M,\ n\asymp P,\ X=MP\asymp x\), subject under (I)
to \eqref{eq:checkedrange}, the smooth mark-dyad partition
\(\eta(a/Y)\) satisfies
\begin{equation}\label{eq:square}
 \sum_{h\in\Z\setminus\{0\}}
 \left|\sum_{\substack{a\in\Aff,\,mn+ah=N}}
     \eta(a/Y)\alpha_m\beta_n\right|^2\ll XYl^{-D}.
\end{equation}
Here the two coefficients are the sifted Vaughan coefficients,
restricted to units modulo \(N\), multiplied by the same source
character \(\upsilon\bmod q\) on both variables and by the phases
separating the product cutoff. On (I) the strip is \((1/10,1/5)\).
On (II), if \(1/10\le d<1/2\), the strip is
\((d,(d+1/2)/2)\). On (II) one may also take any strip
\((e,1/10)\) with fixed \(e>0\).
\end{lemma}

\subsection{Reflection of the determinant}\label{sec:reflect}
For (I) use \(U=V=x^{1/5}\) and \(Z=\exp(l^{0.24})\) as in
\cite[(2.1)]{lww}. For (II) use \(Z=\exp(L^{3/4})\) as in
\cite[(2.1), (5.24)]{guo}.
In either case \(R_Z(m)=\ind_{P^-(m)>Z}\), and the two coefficients
before phases and characters are
\[
 \mu(m)R_Z(m)\ind_{(m,N)=1},\qquad
 c_V(n)R_Z(n)\ind_{(n,N)=1},\qquad
 c_V(n)=\sum_{d\mid n,\,d>V}\Lambda(d).
\]
In particular \(|c_V(n)|\le\log n\). Deleting a nonunit costs
arbitrary log precision before squaring. Every such common prime with
\(N\) exceeds \(Z\), and the union of the corresponding multiples in
\([1,2x]\) has size \(O(xL/Z+L)\). Cauchy's inequality and fixed
divisor moments absorb all divisor weights. The two long sides
have polynomial length. Integer phases and characters on the
long sides have norm at most one.

Under (I) the determinant displacement varies with the total.
The following coordinate change keeps the estimates uniform in \(N\).
Expand the square, with pairs \(a,b\) of marked products. Pairs with a common prime cost \(O_D(XYl^{-D})\).
Their number in the dyad is \(O(Y^2\exp(-c l^{s_1}))\) by
\cite[(4.7)]{lww}. For each product \(\ell\asymp Y\) one has
\(\sum_{h:\,N-\ell h\asymp X}\tau(N-\ell h)^2\ll
(X/Y)l^{O(1)}\). Indeed \(\tau^2\le\tau_4\), and deleting a largest
factor leaves \(d\ll X^{3/4}\), with \((d,\ell)=1\).
Sum \(\tau_3(d)(X/(Yd)+1)\). Cauchy applies this estimate to a
pair of products. For coprime products the determinant condition is
\[
 bmn-ars=N(b-a).
\]
It is equivalent to equality of the two integral quotients. Zero
cannot occur since \(mn\) is odd and \(N\) is even. This explains
the use of both signs of \(h\) after Mellin separation.

Write \(Q_Y\) for the left side of \eqref{eq:square}. To define
\(Q_Y^{\rm maj}\), let \({\mathfrak M}_1\) be the union of the
arcs centred at reduced fractions of denominator \(\le l^{A_0}\)
and radius \(2l^{A_0}/Y\), and put \(e(t)=\exp(2\pi i t)\).
In \(Q_Y^{\rm maj}\) sum over all products \(a,b\) with the same
endpoint coefficients and cutoffs as in the expanded square.
Use the following kernel at \(t=bmn-ars\),
\[
  \ind_{N\mid t}\,\psi_1(t/(NY))
        \int_{{\mathfrak M}_1} e\bigl(\phi(t/N-b+a)\bigr)\,d\phi .
\]
Here \(\psi_1\) is the smooth cutoff of \cite[\S4.1]{lww}, equal
to one on \([-4,4]\). The kernel also follows by taking the
\(N\) inverse images of each original arc under multiplication
by \(N\) on the circle and summing the resulting roots of unity.
For fixed \(a,b\), \(bu\equiv av\bmod N\) has \(O(1)\) possible
\(v\asymp X\) at given \(u\asymp X\), and conversely. Cauchy and
the divisor second moment bound the total absolute endpoint
weight by \(XL^{O(1)}\). Since
\(|{\mathfrak M}_1|\ll l^{3A_0}/Y\), restoring the common-prime
pairs also in this comparison costs \(O_D(XYl^{-D})\).

\subsection{Class lattices and the arithmetic root average under (I)}
\label{sec:classlattice}
Use the list and moment parameters of \cite[(4.10)--(4.13)]{lww},
\(J=\lfloor l^{.01}\rfloor\), \(R=\lceil l^{1/2}/2\rceil\),
and fix \(0<\rho<1\). An edge retains \(J\) primes in each
ordered list of \(J+1\) distinct primes, one list per band. Their
shared product is \(D_1\in[d_0,2d_0)\). The departing and arriving
products of the unshared primes are \(b\) and \(a\). In each list
the arriving prime is excluded from the entire departing list.
The two coefficient positions are \(P_0=(D_1bm,s)\) and
\(Q_0=(D_1ar,n)\). The normalized determinant on them is
\[
 t'=\frac{\det(P_0,Q_0)}{ND_1}=\frac{bmn-ars}{N}.
\]
Both kernels require \(N\mid bmn-ars\). The raw indicator then
tests \(t'=b-a\), and the comparison uses the integral just defined.

\paragraph{States and endpoints.}
A projective class \(C\) modulo \(N\) is the cyclic line generated
by a unimodular pair in \((\Z/N)^2\), with generators identified up
to a unit scalar. Let \(\Lambda_C\) be its inverse image in \(\Z^2\).
Use the direct sum over classes reducing to the odd--odd line modulo
two. A state consists of the label \(C\), a position \(Q\) primitive
in \(\Lambda_C\) in the rectangle
\([H_0M,16H_0M]\times[P,2P]\), \(H_0=d_0Y\), and lists as above
dividing \(Q_1\). Edges keep \(C\) fixed. If \(\gcd(Q_1,Q_2,N)=1\),
the reduction of \(Q\) generates its unique class. A non-unimodular
position lying in several class lattices has a distinct copy in each
in which it is lattice-primitive.

Indeed let \(P_0=(u,v)\) be any ambient primitive root in the
rectangle. Complete it by \(W=(c,d')\) to an oriented unimodular
basis, \(0\le c<u\). Its class lattice is
\(\{Q:N\mid\det(P_0,Q)\}\), since in the basis \(P_0,W\) the
second coefficient must be divisible by \(N\). A basis matrix is
\[
 B_C=(P_0,NW-jP_0),\qquad
 j=\lceil Nc/u\rceil,\qquad \zeta=j-Nc/u,\qquad \det B_C=N .
\]
For \(Q=B_Cz,\ Q'=B_Cz'\) put \(\tau(z)=z_1-\zeta z_2\). Then
\begin{equation}\label{eq:classchange}
 Q_1=u\tau(z),\qquad Q_2=v\tau(z)+Nz_2/u,\qquad
 \det(Q,Q')=N\det(z,z').
\end{equation}
The condition on \(z\) is just \(\gcd(z_1,z_2)=1\).
Intermediate states range over all such primitive \(z\), including
those with even first coordinate. For a band prime \(p\nmid N\), \(B_C\bmod p\) is invertible.
Thus \(p\mid Q_1\) is the single line \([z]_p=\ker((u,Nc-ju)\bmod p)\).
This also tests the primes in the damping factors. Each shared prime
divides both physical first coordinates, so \(D_1\mid\det(z,z')\)
as \((D_1,N)=1\).

The coefficient vectors are supported on positions with both entries
units modulo \(N\). A prime dividing both entries of \(P_0=(D_1bm,s)\)
exceeds \(Z\) by sifting. It avoids \(D_1bN\), divides \(m,s\),
and would divide \((bmn-ars)/N\). This is nonzero since \(b>1\)
is coprime to \(ars\), and its modulus is \(O(Y)<Z\) on both
kernel supports. The same holds at \(Q_0\). Thus every contributing
endpoint is ambient primitive and generates its unique class
modulo \(N\). The unit support at the two physical endpoints
replaces the parity identification of \cite[(4.22)--(4.26)]{lww}.
An intermediate position outside the unit support can enter a moment in its labelled class.
It cannot give an additional term in the endpoint pairing.

Write \(u=s_0H_0M,\ v=t_0P\). In relative coordinates the position
projection is multiplication by the sharp indicator
\begin{equation}\label{eq:tilt}
 \chi(z)=\ind_{1\le s_0\tau(z)\le16}
         \ind_{1\le t_0\tau(z)+\kappa z_2\le2},\qquad
 \kappa=\frac{N}{s_0H_0X}.
\end{equation}
On its support \(1/s_0\le\tau(z)\le16/s_0\),
\(|\kappa z_2|\le31\) and \(|z|_\infty\ll1+H_0X/N\ll 1+H_0\).
In particular it cuts the primitive strip
\(1/s_0\le\tau(z)\le16/s_0,\ |z|_\infty\le 2C_{\rm pos}RH_0\)
of \cite[(4.33)]{lww}. If \(\det(z,w_z)=1\), the ratio tested for
goodness is
\[
 r_z=\tau(w_z)/\tau(z)\pmod1 .
\]
Any two admissible \(w_z\) differ by an integer multiple of \(z\),
so the ratio is well defined. Equivalently one takes the first
coordinate ratio of a class-lattice complement of determinant \(N\)
to its position. At the root \(z=(1,0)\) the ratio is \(-\zeta\bmod1\).

Give each state measure \(\prod_i V_i^{-(J+1)}\). Denote list
symmetrization by \(\mathcal S\), and the projection onto lists
passing the two tests \cite[(4.14)--(4.15)]{lww} at \(r_z\) by
\(\mathcal G\). The operator \(T=\mathcal G\mathcal S
\mathcal K \mathcal S\mathcal G\) uses, in \(\mathcal K\), the
integral subtracted from the raw indicator at
\(t'=\det(z,z')/D_1\), times
\[
 \frac{d_0}{D_1}\eta(a/Y)\eta(b/Y)\psi_1(t'/Y)
 \rho^{(\omega(Q_1)+\omega(Q'_1)-2K(J+1))/2}.
\]
Here \(\omega\) counts distinct band primes and a fresh choice in
band \(i\) has coefficient \(V_i^{-1}\) before line averaging.
The joint list weight \(\prod_i V_i^{-(J+2)}\) is the same on
reversal. At original endpoints the damping is one by sifting.
This identifies the signed operator and its adjoint in the new
coordinates prior to taking a moment.

\paragraph{Counting roots.}
Put \(U_0=H_0M,\ V_0=P\). Both exceed \(x^{1/6}\) for large \(x\)
under (I). At a fixed squarefree product of marking primes \(S_0\)
we count the inverse graph \(cv\equiv-1\bmod u\),
\(d'=(1+cv)/u\), with a prescribed basis matrix modulo
\(q_0=2S_0\).
Take \(c\) to be the unique representative in \([0,u)\). Thus the
inverse graph determines \(c/(uq_0)\) and its multiple
\(-Nc/(uq_0)\bmod1\) on the circle. Count this last coordinate
jointly with \(c/(uq_0),v/(uq_0)\). Locating it in
\((j_0+I)/q_0\) specifies \(-j\equiv j_0\bmod q_0\) and
\(\zeta\in I\), since \(-Nc/u=-j+\zeta\). For \(U_0\le V_0\), smooth the torus intervals
at \(U_0^{-.04}\) and truncate the frequencies at \(F=U_0^{.08}\).
In the complete inverse sums of \cite[Appendix A, (A.2)--(A.4)]{lww}
the two \(c\)-frequencies combine to \(h-Nh'\). For nonzero
\(v\)-frequency \(h_v\) the gcd in the Kloosterman bound is bounded
by \(q_0|h_v|\). The complete sum is \(O(U_0^{.775}q_0^{O(1)})\).
The Fourier interval coefficients have total norm \(O(\log^3 F)\).
At \(h_v=0,\ (h,h')\ne(0,0)\), one has \(h-Nh'\ne0\), since \(N>F\).
Summing the Ramanujan bound first over \(u\asymp U_0\) uses
\(\sum_{u\asymp U_0}(h-Nh',u)\ll U_0\tau(|h-Nh'|)\).
Since \(|h-Nh'|\le(N+1)F=x^{O(1)}\), its divisor count is
\(x^{o(1)}\). The total normalized error here is
\(O(F^2U_0^{-1}x^{o(1)})\).
The zero frequency gives normalized density
\(ds_0\,dt_0\,d\zeta/(3\zeta(2))\) for the primitive odd--odd roots,
with independent uniform lines at primes of \(S_0\).
In fact, for fixed \(j\bmod p\), right multiplication on a first
row by \(\left(\begin{smallmatrix}1&-j\\0&N\end{smallmatrix}\right)\)
permutes the nonzero rows modulo \(p\). Each kernel line has \(p-1\)
rows and every nonzero row has \(p\) determinant-one completions.
CRT supplies \(\prod_{p\mid S_0}(p+1)^{-1}\), and the density of the
ambient primitive odd--odd roots is
\(\tfrac14\prod_{p>2}(1-p^{-2})=1/(3\zeta(2))\).
This larger root set is legitimate. With \(u_P\) the indicator of
a position over all its lists, each
\(\langle u_P,(TT^*)^Ru_P\rangle\) is nonnegative. We may sum these
diagonal entries over all ambient primitive odd--odd roots when
bounding their sum over the unit-supported coefficient positions.
For \(V_0<U_0\), the inverse coordinate at the interchanged
root \((v,u)\) is \(\widetilde c=v-d'\). The identity
\(-Nc/u=-N+N\widetilde c/v+N/(uv)\) follows from \(ud'-vc=1\).
After division by \(q_0\), moving the constant \(-N/q_0\) to the
tested interval replaces \(j_0\) by \(j_0+N\bmod q_0\). This
preserves its parity since \(N\) is even. We take the interval on
the circle, including both pieces if it crosses zero. The remaining
translation \(N/(q_0uv)\) and its derivatives of each fixed order
\(\nu\) in the scaled variables are \(O_\nu(N/(q_0H_0X))\).
Subdivide the two scaled coordinate intervals
into boxes of side \(T_0^{-\varepsilon_0}\),
\(T_0=\min(U_0,V_0)\). Freezing the translate there moves an interval
endpoint by \(O(T_0^{-\varepsilon_0})\), since \eqref{eq:checkedrange}
gives \(N/(H_0X)\ll L^{c_0}/H_0\ll1\). Bracketing the interval
on each box costs this much in total normalized volume. The direct
count's error is multiplied by \(O(T_0^{2\varepsilon_0})\).
Take \(\varepsilon_0\) less than a quarter of its power saving.
In both scale orders we obtain an additive normalized discrepancy
\(q_0^{O(1)}x^{-\sigma_0}\) for an absolute \(\sigma_0>0\),
using \(T_0>x^{1/6}\).

For clarity we pass from this box count to the \(2R\)-edge moment.
Every relative position lies in the strip above, and
\(\log H_0=O_K(l^{.21})\). The log of the absolute path and list
enumeration cost is
\[
 O_K\bigl(R\log(RH_0)+R(J+1)(l^{.2}+\log(J+1))\bigr)
    =O_K(l^{.73}).
\]
Keep each active prime exact. At any other prime the mean deficit
of the damping is at most \((2R+1)/(p+1)\), since there is one
line per visit. Bonferroni at two consecutive degrees ending at
\(b_0=\lceil l^{.76}\rceil\) has model gap at most
\((C_K(2R+1))^{b_0}/b_0!\). This absorbs the absolute path cost.
For both bounding polynomials
\(\log S_0\ll_K (R(J+1)+b_0)l^{.2}\ll_K l^{.96}\). All retained
term and line choices cost \(x^{o(1)}\).

There are also sharp faces in the three real root variables. For
\(E_1=s_0\tau(z)\), \(E_2=t_0\tau(z)+\kappa z_2\), the transverse
derivatives \(\partial_{s_0}E_1=\partial_{t_0}E_2=\tau(z)\)
are bounded below by \(1/16\) on the relevant strip. The other
derivatives include
\[
 \partial_{s_0}E_2=-\kappa z_2/s_0,\qquad
 \partial_\zeta E_1=-s_0z_2,\qquad
 \partial_\zeta E_2=-t_0z_2,\qquad
 \partial_\zeta\frac{\tau(w_z)}{\tau(z)}
              =-\frac{1}{\tau(z)^2}.
\]
The first is bounded on the relevant faces. The next two are
\(O(1+H_0)=x^{o(1)}\). The last has one sign with magnitude
between \(16^{-2}\) and \(16^2\). One may take
\(|w_z|_\infty\ll1+|z|_\infty\).
The products, comparisons and integer translates in the two
goodness tests give just \(x^{o(1)}\) breakpoints, including those
of the test on the total weight of exceptional draws. On cubes
of side \(x^{-\sigma_0/8}\), a position face therefore costs
\(x^{-\sigma_0/8+o(1)}\) in volume by integration in its transverse
variable. The goodness faces have the same bound by monotonicity in
\(\zeta\). The discrepancies on all cubes total
\(x^{-5\sigma_0/8+o(1)}\). This includes boundary cubes.
The two errors and the Bonferroni gap times the path cost are
\(O_A(l^{-2RA})\). Off these faces all remaining kernel factors
are constant in the real variables at fixed discrete data.
Thus the normalized arithmetic moment on the enlarged root set is
the integral, with the density above, of the moment with one
independent uniform projective line per prime. The same calculation
on an absolute one-edge kernel, allowing failure of goodness at
either endpoint, has error \(O_A(l^{-A})\).

\subsection{The signed edges in the class lattice under (I)}
\label{sec:momentI}
Fix \(s_0,t_0,\zeta\). We verify the estimates of
\cite[(4.39)--(4.62)]{lww} for this particular relative position
space. Write \(n_*=2R\), let \(p_{\min}\) be the smallest band prime,
and put \(m_*=J+1\), \(H_{\rm mem}=\lceil l^2\rceil\).

\paragraph{Line averaging and absolute bounds, (4.33)--(4.41).}
For a fixed path \(z_0,\ldots,z_{n_*}\), set
\(q_0'=q_{n_*}'=\sqrt\rho,\ q_j'=\rho\) in the interior. Let
\(A_p\) be the set of indices at which \(p\) is active. Its
line average is precisely
\[
 \frac1{p+1}\sum_{\ell_p\in\mathbb P^1(\mathbb F_p)}
   \prod_{j\in A_p}\ind_{\ell_p=[z_j]_p}
   \prod_{j\notin A_p}\bigl(1-(1-q_j')\ind_{\ell_p=[z_j]_p}\bigr).
\]
Every \([z_j]_p\) is defined by lattice primitivity. The active
list weights give one \(V_i^{-1}\) per consecutive run of activity
in band \(i\). For a never-active prime expand the product by first
and last selected hit. For an active prime the active lines must
coincide. Expansion on either side of the first and last activity
gives the same stored line. These are exactly the factors in
(4.37)--(4.38). They give the product of auxiliary operators
\(G_0E_0G_1\cdots E_{n_*-1}G_{n_*}\), with distinct initial and
newly drawn prime labels. Here \(G_j\) appends or removes stored
prime-line pairs at fixed position, and \(E_j\) traverses the
edge, transferring entries between active lists and stored pairs.
Both sides of the identity acquire the same
\(\prod_{j=0}^{n_*}\chi(z_j)\): \(G_j\) fixes \(z_j\) and
\(\chi^2=\chi\). This argument also covers an intermediate
ambient nonprimitive position.

In the auxiliary measure (4.35), set
\(b'_p=1-\sum_j(1-q'_j)/(p+1)\) and
\(\nu_i(p)=1/(V_i(p+1)b'_p)\). Thus
\[
 0<\prod_p b'_p\le1,\qquad
 pV_i\nu_i(p)=1+O(R/p),\qquad
 \Delta:=\max_{i,p}\nu_i(p)\ll\exp(-l^{1/10}).
\]
Count the positions and use symmetric functions of the \(k_i\)
stored pairs in each band, with factorial measure \(1/k_i!\).
With the weight \(v_0^{\sum k_i}\) of (4.39), the absolute
weighted row and adjoint row of \(G_j\) are \(O_{K,\rho}(1)\):
the add/remove factorials are unchanged and multiplication by
\(\chi\) commutes with every memory and list permutation.
For \(E_j\) fix the source \(z\) and determinant \(j_1\).
All integral targets have the form
\begin{equation}\label{eq:targetstrip}
 z'=h z+j_1 w_z,\qquad
     h+j_1\,\frac{\tau(w_z)}{\tau(z)}
                 =\frac{\tau(z')}{\tau(z)}\in[1/16,16].
\end{equation}
The ratio bound uses the \emph{same} \(s_0\) at both positions.
There are at most 17 integers \(h\), even before imposing
primitivity and \(\chi(z')\). The raw edge has one \(j_1=D_1(b-a)\).
The comparison has \(O(Y)\) possibilities for \(j_1/D_1\),
each of mass \(O(l^{3A_0}/Y)\).
At most \(H_{\rm mem}^K\) choices come from the stored pairs.
The row and adjoint row bounds are therefore
\(O_{K,\rho}(H_{\rm mem}^K(1+l^{3A_0}))\le l^{C_*}\),
as in (4.41), also with bounded multipliers symmetric in the old
memory indices. Here and below \(C_*\) is fixed after \(A_0,K\).

\paragraph{The clean signed edge, (4.42)--(4.46).}
On an edge with no memory transfer fix the shared lists,
their lines, and the memory. Partition \(z_2/\tau(z)\) into
intervals of length \(H_0\). Since
\[
 \frac{z_2'}{\tau(z')}-\frac{z_2}{\tau(z)}
    =\frac{\det(z,z')}{\tau(z)\tau(z')},\qquad
                  |\det(z,z')|\ll D_1Y\ll H_0 ,
\]
only boundedly many neighbouring intervals interact. In a nonzero
block choose a good position \(z_*\) incident to its shared list
and a complement \(w_*\) with \(\det(z_*,w_*)=1\).
In this basis equality of the lines at \(p\mid D_1\) says the
second coefficient is \(0\bmod p\). Since \(D_1\) is squarefree
the shared-prime lattice is exactly
\begin{equation}\label{eq:sharedlattice}
 \Z z_*+\Z D_1w_*,\qquad z=h z_*+vD_1w_*,
 \qquad \alpha=D_1\frac{\tau(w_*)}{\tau(z_*)}.
\end{equation}
More precisely the common-line tests on primitive positions are
membership in this lattice together with primitivity. The slope
bound within the block gives \(|v|\ll H_0/D_1\ll Y\).
The strip gives \(1/16\le h+v\alpha\le16\).
The first goodness test (4.14) at this very omission \(D_1\) gives
\(\|k\alpha\|_{\mathbb R/\Z}>Y^{-.7}\) for \(1\le k\le Y^{.2}\).

The lattice of \((v/Y,h+v\alpha)\) has covolume \(1/Y\). Its
shortest nonzero length \(\delta_1\) is at least \(Y^{-.8}\):
a shorter vector has \(0<|v|<Y^{.2}\) and contradicts the
preceding separation. Pigeonholing \(\{v\alpha\}\) for
\(0\le v\le\lceil\sqrt Y\rceil\) gives \(\delta_1\ll Y^{-1/2}\).
Complete a shortest vector to a basis and reduce the parallel
component of the second vector modulo the first. Their perpendicular
separation is \(1/(Y\delta_1)\), so the bounded region in these
coordinates fits into an integer-coordinate box with sides
\(A'\asymp1/\delta_1,\ B'\asymp Y\delta_1\). In particular
\(A'B'\asymp Y\) and \(Y^{.1}\le A',B'\le Y^{.9}\) for large
\(Y\). Write \(z=B_1 k,\ z'=B_1 k'\) in the corresponding
positively oriented basis of \eqref{eq:sharedlattice}. Then
\(\det B_1=D_1,\ \det(z,z')/D_1=\det(k,k')\).

For the clean edge first allow equality of departing and arriving
unshared primes. Each unshared product \(a=\prod_i p_i\) has unique band labels.
Its mass \(\mathfrak m(a)=\prod_i\nu_i(p_i)\) is \(O_K(1/Y)\)
on the dyad. Convert to counting measure and
extend by zero to the box times \(\Z\) in the product variable.
The signed part there has kernel
\[
 \frac1Y\psi_1\!\left(\frac{\det(k,k')}{Y}\right)
 \int_{\mathbb T\setminus\mathfrak M_1}
          e\!\left(\phi(\det(k,k')-b+a)\right)\,d\phi .
\]
The factors \(\eta(a/Y)\sqrt{Y\mathfrak m(a)}\) and its analogue
at \(b\), list and goodness tests, primitivity, and damping from
the fixed memory are bounded endpoint multipliers. In particular
the second, tilted test in \eqref{eq:tilt} is multiplication by
\(\chi(B_1 k)\) or \(\chi(B_1 k')\) at the respective endpoint.
Thus the actual matrix is an isometric compression of \(D_s E D_t\)
with \(\|D_s\|,\|D_t\|\ll_{K,\rho}1\), and \(d_0/D_1\) is bounded
on this block. This proves the applicability of (4.45) even to
the sharp cut.

Fourier transformation in the unshared product and inversion of
\(\psi_1\) give a determinant matrix at
\(\xi=\phi+v/Y,\ \phi\notin\mathfrak M_1\). The tail
\(|v|>l^{A_0}/2\) has arbitrarily high log precision. Otherwise
Dirichlet approximation gives a reduced denominator
\(l^{A_0}<d\le\lceil Y/l^{A_0}\rceil\): a smaller \(d\)
would put \(\phi\) in the arcs of radius \(2l^{A_0}/Y\).
The tensor product of the \(A'\)-by-\(B'\) exponential matrix
and its conjugate transpose has norm, after division by \(Y\),
\[
 \ll 1/d+Y^{-.1}\log(2Y)+d\log(2d)/Y.
\]
Indeed the Gram row sum for one factor is
\(O((A'/d+1)(B'+d\log(2d)))\) by spacing in blocks of length
\(d/2\), as in (4.46). Restoring the cross-edge exclusion costs
\(O_{K,\rho}((1+l^{3A_0})\Delta)\) by a prescribed prime atom and
\eqref{eq:targetstrip} in both directions.
Since \(\log Y\ll_K l^{.2}\), this gives the clean saving
\(O_{K,\rho}(l^{.2-A_0}+Y^{-.1}\log(2Y))\).

\paragraph{Edges with memory transfer, (4.47)--(4.51).}
Let \(I\) be the groups promoting a stored pair to the target list
and \(S_1\) the groups storing a departing entry. If \(I\ne\varnothing\),
fix one promoted index in \(i_*=\max I\), with prime \(p_*\) and
line \(\ell_*\). There are at most \(H_{\rm mem}\) choices.
Write \(T_f\) for the product of fresh draws outside \(I\) and
\(Z_*\) for the other promoted prime product. With the full
departing product \(P_{\rm full}=D_1 b\), the raw equation is
\[
 j_1=P_{\rm full}-D_1p_*Z_*T_f,\qquad
        j_1\equiv P_{\rm full}\not\equiv0\pmod{p_*}.
\]
The cross-edge exclusion gives the nonvanishing. In the basis
\((z,w_z)\), \([hz+j_1w_z]_{p_*}=\ell_*\) is impossible or fixes
one \(h=h_*\bmod p_*\), independently of \(D_1,Z_*\).
With the real lift \(r=\tau(w_z)/\tau(z)\), \eqref{eq:targetstrip}
implies
\[
 \left\| D_1 Z_* T_f r-\frac{P_{\rm full}r+h_*}{p_*}
            \right\|_{\mathbb R/\Z}\le16/p_* .
\]
For a good source (4.15) separates the phases from distinct
\(D_1Z_*\) by \(100\exp(-l^{s_{i_*}})\), except for fresh draws of
harmonic mass at most \(\exp(-l^{s_{i_*}}/4)\). The auxiliary fresh
mass is comparable by (4.36). The displayed arc has diameter at
most \(32/p_*\le32\exp(-l^{s_{i_*}})\). Hence at most one product
survives. Its primes in the source lists recover \(D_1\), and the
others recover \(Z_*\). This fixes one omission in each distinct
source list and gives symmetrization weight \(m_*^{-K}\).
The determinant permits \(O(1)\) targets. At a target with \(h'\)
eligible old pairs the sum over the choice of one such pair is
bounded by \(h'\vartheta^{h'-1}=O_\vartheta(1)\), for the fixed
damping parameter \(0<\vartheta<1\) in (4.38).
Thus the absolute raw row with a promotion is
\[
 \ll_{K,\rho} H_{\rm mem}m_*^{-K}
       +H_{\rm mem}^K\exp(-c l^{1/10}).
\]
Without a promotion the row is \(O_{K,\rho}(1)\) by
\eqref{eq:targetstrip}. Reversal interchanges \(I\) and \(S_1\)
and negates the determinant, preserving the line and arc counts.
Since one of these sets is nonempty, weighted Schur gives a raw
norm \(O_{K,\rho}(l^{1-.005K})+O_A(l^{-A})\).

On a comparison edge the source is again good for the chosen
omission \(D_1\). The common lines and the strip therefore give
the same \(B_1\) and box as in \eqref{eq:sharedlattice}, even
when an unshared entry is promoted. Its prime \(p\) is coprime to
\(D_1N\). The target line in \(B_1\) coordinates is a nonzero
linear congruence. Counting all box points, by fixing one
coordinate and counting a residue in the other, gives
\[
 O(A'B'/p+\max(A',B'))=O(Y(p^{-1}+Y^{-.1})).
\]
Multiply by \(O(l^{3A_0}/Y)\) and sum over at most
\(H_{\rm mem}^K\) choices. Use (4.41) on the opposite Schur side,
or reverse the edge when only \(S_1\) is nonempty. The norm is
\(O_{K,\rho}(l^{C_\dagger}(p_{\min}^{-1}+Y^{-.1})^{1/2})\)
for some fixed \(C_\dagger=C_\dagger(K,A_0,\rho)\).
This is \(O_A(l^{-A})\) for every fixed \(A\). Together these bounds give
\(\|E_j\|\le l^{-G}\) for any prescribed \(G\) by taking
\(A_0>G+3\), then \(K>200(G+3)\), before fixing the exponents
\(s_i\). In all three estimates the tilt has entered through
endpoint multiplication or an upper count over the full strip.

\paragraph{Truncation and distinct labels, (4.52)--(4.62).}
We give the summation because an absolute estimate for every
edge would lose the clean-edge cancellation. Fix a desired moment
precision \(E_{\rm tr}>0\) and use \(G=E_{\rm tr}+5\).
In the expansion by lifetimes of prime-line pairs, the truncation
at \(H_{\rm mem}\) costs
\[
 2^{-H_{\rm mem}+2KR}\exp(O_{K,\rho}(l^{.74}))
       \ll_A l^{-A n_*}.
\]
Indeed (4.53) doubles births before bounding their absolute
sum. A path over the cutoff has at least \(H_{\rm mem}-2KR\)
auxiliary births after allowing the edge transfers. The per-prime
sum for never-active lifetimes is at most \(1+O_\rho(R/p)\).
The \(O_K(J+R)\) active labels have at most \((2R+2)^2\) choices
each for their two ends. The remaining path and list cost was
bounded above by \(\exp(O_K(l^{.73}))\) in
Section~\ref{sec:classlattice}. All these are upper counts with
\(\chi\le1\).

After truncation, index the initial entries, fresh edge draws and
new memory coordinates by a set \(\mathcal B\) of size at most
\(K m_*+K n_*+K(n_*+1)H_{\rm mem}\).
Only performed draws are compared. Distinctness is the signed
sum over partitions of equal performed labels in (4.55): each
nontrivial block \(C\) has coefficient
\((-1)^{|C|-1}(|C|-1)!\). This is the permutation-cycle expansion
on each equal-value class. At rank \(r=\sum_C(|C|-1)\) the absolute
coefficient sum is at most \(|\mathcal B|^{2r}\), by encoding a
permutation by \(r\) transpositions. In chronological order every
nonfirst draw of a block has prescribed prime mass at most
\(\Delta\). For an edge this follows from \eqref{eq:targetstrip}
after fixing its draws. For a batch of new stored pairs the line
is fixed by the current position and the summation retains the
factorial denominator. Thus (4.57)--(4.58) give an absolute bound
\(l^{C_*(n_*+1)}(C_{K,\rho}\Delta)^r\) per partition,
enlarging \(C_*\) to absorb fixed factors.

Split at \(r_0=\lceil C_1 n_*\log l/l^{1/10}\rceil=o(n_*)\).
Since \(C_{K,\rho}|\mathcal B|^2\Delta\le\exp(-l^{1/10}/2)\)
eventually, summing \(r\ge r_0\) gives
\(O(l^{-n_*(E_{\rm tr}+4)})\) on choosing \(C_1\) after \(C_*\).
For \(r<r_0\) use additive character orthogonality for each equality
to the earliest address in its block, as in (4.61). The resulting
unit phases and flags for performed draws affect at most \(2r\)
addresses. A phase assigned to an ordered batch of new memory pairs
may be averaged over permutations of that batch against its symmetric
continuation. This gives bounded choice multipliers preserving
symmetry in old indices. The factor \(\chi(z)\) depends on none of
these indices. The touched edges have the crude norm \(l^{C_*}\).
All other edges retain \(l^{-G}\), and each \(G_j\) has bounded norm.
By (4.35)--(4.36) the squared norm of the empty-memory endpoint is
\(\prod_i(\sum_{p\in{\cal P}_i}\nu_i(p))^{m_*}
=\exp(O_K(m_*R/p_{\min}))=1+o(1)\).
Consequently the contribution below \(r_0\) is at most
\[
 C_{K,\rho}^{\,n_*+1}\sum_{r<r_0}|\mathcal B|^{2r}
         l^{-G(n_*-2r)+2C_*r}\ll l^{-n_*(E_{\rm tr}+4)}.
\]
This proves (4.62) uniformly in the real root parameters for
\eqref{eq:tilt}. Multiplying by \(\prod b'_p\le1\), integrating
over the bounded root box and using its discrepancy gives
\begin{equation}\label{eq:classmoment}
 \sum_{P_0\ {\rm coefficient\ positions}}
     \langle u_{P_0},(TT^*)^R u_{P_0}\rangle
       \ll H_0 X\,l^{-2R E_{\rm tr}} .
\end{equation}

\paragraph{From diagonal moments to the comparison.}
Within each class partition \(Q_2/(NQ_1)\) into intervals of
width \(H_0/(H_0M)^2\). The determinant between neighbouring
endpoints divided by \(N\) is \(O(H_0)\), so an edge meets only
boundedly many nearby intervals. Fix a lattice-primitive pivot
in a block. The determinant against it divided by \(N\) takes
\(O(H_0)\) integral values there. For each value solutions differ
by multiples of the pivot, with \(O(1)\) in the first-coordinate
range. This bounds the number of positions in the block.

Let \(G(Q_1)\) be the part of \(Q_1\) supported on the band primes,
with multiplicities. The endpoint vector is zero unless the
coordinates are units modulo \(N\) and \(G(Q_1)\) is a squarefree
product of exactly \(m_*\) primes in each band. On this support set
\(F(Q)=\overline{\alpha_{Q_1/G(Q_1)}}\beta_{Q_2}\).
Its value is constant over the lists at \(Q\) and
\(\overline{F(P_0)}F(Q_0)
  =\alpha_m\overline{\alpha_r}\beta_n\overline{\beta_s}\).
This also locates the source characters in the two endpoint vectors.
For \(|\alpha_m|,|\beta_n|\le l^{C_3}\), (4.63) gives
\(\|F\|\ll(H_0X)^{1/2}l^{2C_3},\ \|F\|_\infty\le l^{2C_3}\).
Indeed a fixed full list of product \(d\) has \(O(H_0X/d)\)
positions, and the sum of \(1/d\) against the normalized lists
is at most one. For a block \(j\), let \(d_j\) be the sum of the
diagonal moments of its coefficient positions. The matrix
\((\langle u_P,(TT^*)^R u_Q\rangle)_{P,Q}\) on just these positions
is positive semidefinite, so its norm is at most \(d_j\).
Hence, writing \(F_j=\sum_P F(P)u_P\),
\(\langle F_j,(TT^*)^RF_j\rangle\ll H_0\|F\|_\infty^2d_j\).
Spectral H\"older bounds \(\|T^*F_j\|^2\) by
\(\|F_j\|^{2-2/R}\langle F_j,(TT^*)^RF_j\rangle^{1/R}\).
Summing against the neighbouring restrictions of a second endpoint
vector \(F'\) gives
\[
 |\langle F,TF'\rangle|\ll
 \|F'\|\|F\|^{1-1/R}
       \bigl(H_0\|F\|_\infty^2\textstyle\sum_j d_j\bigr)^{1/(2R)}.
\]
The source blocks are disjoint, the neighbours have bounded
overlap, and H\"older here has exponents \(2,2R/(R-1),2R\) over
all classes and blocks together. By \eqref{eq:classmoment} and
\(\log H_0=O_K(l^{.21})\), the bound is
\(O(H_0Xl^{-E_{\rm tr}+4C_3})\).

To remove the goodness projections in the pairing, bound the
absolute kernel for one bad endpoint, reversing the edge for the
other. For fixed lists the root ratio \(-\zeta\bmod1\) is uniform.
The union bound in (4.16) costs \(2m_*^K Y^{-1/2}\) for the first
test. For the second test the lower-band product count for fixed
\(i_*\) is \(\exp(o(l^{s_{i_*}}))\) by separation of the exponents.
Summing over pairs of products and applying Markov to the exceptional
fresh-draw mass gives \(O_K(\exp(-c l^{1/10}))\).
For any ratio the one-edge counts are \(O(1)\) raw and
\(O(Y)|\mathfrak M_1|\) in comparison by \eqref{eq:targetstrip}.
The list and line mass is at most one after dropping compatibilities:
each distinct prime in the union gives \(1/(V_i(p+1))\).
The one-edge discrepancy above therefore restores goodness at
arbitrary logarithmic precision.

Finally divide the pairing by \(d_0\) and sum the padding dyads.
The factor \(1/D_1\) turns the ordered pads into independent
draws with law \(1/(pV_i)\), leaving the factors \(\prod_iV_i^{-2}\).
For fixed coprime \(a,b\) the chance of a repeated pad or a hit on
their primes is \(O_K(m_*^2\exp(-l^{1/10}))\).
The absolute raw and comparison sums against this loss are
\(O(XY l^{O(1)})\) by the translated divisor count and the
congruence estimate in Section~\ref{sec:reflect}. These estimates
also restore pairs with \((a,b)>1\). There are \(O_K(l)\) pad
dyads, and \(\prod_i V_i^{-2}\asymp_K1\). Taking \(E_{\rm tr}\)
larger than the requested precision plus \(4C_3+2\), before
choosing \(A_0,K\), proves
\[
       Q_Y-Q_Y^{\rm maj}\ll_D XYl^{-D}
\]
on the range \eqref{eq:checkedrange}, as required under (I).

\subsection{The major arcs at a reflected total}\label{sec:majorI}
For (I) we derive the major-arc bound from the kernel of
Section~\ref{sec:reflect}. Write \(u=bmn,\ u'=ars\), so the kernel
requires \(u\equiv u'\pmod N\). At an arc centred at the reduced
fraction \(c/k_0\), with \(k_0\le l^{A_0}\), both products are units
modulo \(Nk_0\).
Indeed all their factors are coprime to \(N\), the band primes in
\(a,b\) exceed \(l^{A_0}\), and \(m,n,r,s\) are \(Z\)-rough with
\(Z>l^{A_0}\). Express the congruence modulo \(N\) by character
orthogonality and expand the periodic factors modulo \(k_0\) on
its units. Smooth cutoffs of
\(a/Y\) and the determinant divided by \(NY\) are separated by
Fourier inversion in the two logarithmic product variables. In the
normalization where the three polynomials \(\mathcal P,M,P\) are divided
by \(Y\prod V_i,M,P\), respectively, the prefactor is
\(YX^2/T,\ T=\max(1,X/N)=O(1)\). Indeed the arc measure is
\(d\lambda_0/Y\), the two mark sums give \(Y^2\), and the two
long products give \(X^2\). Scaling the first Fourier frequency
gives \(1/T\). The cutoff depends on the long products through
\(X/N=O(1)\) and on \(\lambda_0\) through \(|\lambda_0|\le 2l^{A_0}\).
Its mixed derivatives of order \(j\) cost \(O_j(l^{C_0j})\).
This yields a transform bounded by
\(O_j((1+|t_1|/l^{C_0})^{-j}(1+|t_2|/l^{C_0})^{-j})\)
at frequencies \(t_1,t_2\).
For the character expansion put \(G=(\Z/(Nk_0))^\times\) and let
\(J_0\) be the kernel of projection to \((\Z/N)^\times\).
Expand \(e(cu/(Nk_0))\)
on every fibre \(\widetilde wJ_0\), using one representative
\(\widetilde w\) for both endpoints. Every character of \(J_0\) extends to \(G\), and the magnitudes
of the normalized Fourier coefficients are at most one. On the
constraint that the endpoint products \(u,u'\) reduce to the same
\(w\bmod N\), Cauchy's inequality bounds the two exponential sums
by the diagonal squares of the corresponding character sums.
There are \(|J_0|\le k_0\) extensions to choose as representatives
of the dual quotient and at most \(k_0\) small twists at each
marked endpoint. Within each diagonal square,
\(\sum_w|\sum_{u\equiv w\ (N)}c_u|^2
=\var(N)^{-1}\sum_{\chi\bmod N}|\sum_u c_u\chi(u)|^2\)
on units. In particular the fibre calculation retains the
orthogonality normalization even for \((k_0,N)>1\).

With \(\chi\bmod N\) the averaging character, the two long
polynomials carry \(\xi=\chi\psi\upsilon\), and the mark carries
\(\xi_b=\chi\psi\psi'_b\). The latter auxiliary twist has modulus
dividing \(k_0\). Character extensions to noncoprime moduli may
equivalently be made on their least common multiple. Restriction
to units is understood. Primes in the bands avoid \(Nqk_0\).
The elementary expansions at \(k_0\), their coefficients and the
number of arcs cost \(l^{O(A_0)}\). The character average modulo
\(N\) retains the divisor \(\var(N)\). Cauchy between the two
conjugate products reduces the claim to
\begin{equation}\label{eq:QR}
 \frac{1}{\var(N)}\sum_{\chi\bmod N}
   \int_{|t|\le l^{C_2}}
   |\mathcal P_{\xi_b}(t)M_\xi(t)P_\xi(t)|^2\,dt
          \ll_D N^{-1}l^{-D}.
\end{equation}
Indeed for all real \(t\), the coefficient of \(v\asymp X\)
in the product of the long polynomials has modulus at most
\(l\tau(v)/X\). Its squared norm is \(O(l^5/X)\).
Each residue modulo \(N\) has \(O(1)\) such integers, so the same
bound holds for the character average by orthogonality. This bound
and \(|\mathcal P|\ll l^{O(1)}\) also control the Fourier tails, taking
\(C_2>C_0+2\) and then \(j\) sufficiently large.

If \(\cond(\xi)>l^{A_0+C+2}\), \(\xi_b\) is nonprincipal,
since otherwise the conductor of \(\xi\) divides \(k_0q\).
On a prime dyad \([P_0,2P_0]\), the zero-free half-plane gives
\[
 \max_{P_0\le v\le2P_0}
 \left|\sum_{P_0<p\le v}\frac{\xi_b(p)p^{it'}}p\right|
       \ll P_0^{-1/16}L^{O(1)}\qquad(|t'|\le N^3).
\]
For this use truncated Perron for \(-L'/L\), shift to
\(\Re s=15/16\), and remove prime powers by partial summation.
The logarithmic derivative there is \(O(\log^2(N(|t|+3)))\)
by the zero-free margin and the local zero count. The primes
omitted by inducement cost \(O(L/P_0)\). Mellin inversion of
the smooth mark cutoff separates one band, with at most a fixed
log power of dyads and transform norm. Since \(P_0\ge\exp(l^e)\)
this gives \(\sup|\mathcal P_{\xi_b}|\ll_D l^{-D}\) for every \(D\).
Use the preceding mean square for \(MP\).
For the other characters there are \(l^{O(A_0+C)}\) primitive
inducers and at most one \(\chi\bmod N\) for each inducer and
fixed extension on the common group of units. The normalized
sifted M\"obius polynomial is \(O_D(l^{-D})\). One direct proof
writes \(\mu R_Z=\mu*1_{\text{\(Z\)-smooth}}\), truncates the
smooth factor at \(M^{1/2}\), and applies Siegel--Walfisz for
\(\mu\) at the small primitive conductor, with partial summation
for polylogarithmic heights. The harmonic tail is
\(\ll (\log Z)^{O(1)}\exp(-c_\delta l/\log Z)\) by Rankin
at \(1-1/\log Z\). Primes of \(N\) exceeding \(Z\) cost \(O(L/Z)\).
This works at every fixed polynomial length, including the
principal inducer. Bound the other two polynomials trivially
and use \(N/\var(N)\ll\log L\).
This proves \eqref{eq:QR}. Multiplication by \(YX^2/T\)
proves the major-arc estimate and completes Lemma~\ref{lem:square}
under (I).

\subsection{The square under (II)}\label{sec:kcsquare}
Under (II) the square is a case of the bilinear estimate of Karalis
and Cleveland at the target \(N\), the second assertion of
\cite[Proposition~10.3(i)]{kcb}. We use this second assertion, a
bound for the square over the cofactors, because the cofactor weight
\eqref{eq:cofactor} is bounded only by \(\tau(h)\). For an admissible
family of bands with products \(a\in\Aff\) and \(V=\prod_iV_i\) they
put
\[
 S_Y(q)=V^{-1}\sum_{\substack{a\in\Aff,\ m,n\\ N-mn=aq}}
        \phi(a/Y)\,\alpha_m\beta_n\qquad(q\in\Z),
\]
where \(\phi\ge0\) is smooth, supported on \([1,4]\), and
\(\sum_{Y\in2^{\Z}}\phi(y/Y)=1\) for \(y>0\)
\cite[Definition~2.1 and \S3.1]{kcb}. Under the conditions verified
below they prove \(\sum_{q\in\Z}|S_Y(q)|^2\ll XYL^{-E}\) for every
scale \(Y\). Take \(\eta=\phi\) and \(h=q\). Since
\(1/2\le V_i\le1\) \cite[(2.3)]{kcb}, and \(S_Y(0)=0\) because
\(m>1\) is coprime to \(N\), the left side of \eqref{eq:square} is
\(V^2\sum_q|S_Y(q)|^2\le\sum_q|S_Y(q)|^2\). With \(l=L\) and
\(E\ge D\) this gives \eqref{eq:square}. Their conditions hold as
follows.
\begin{enumerate}
\item \emph{Parameters.} A strip of Lemma~\ref{lem:square} under (II)
has its closure in \((0,1/2)\). Choose \(\theta_2<1/2\) above it, and
in \cite[(2.2)]{kcb} take \(\zeta=2/3\), \(\varrho=1/2\) and
\(\iota=(1-2\theta_2)/4\). Then \(\theta_2<\zeta<1\) and
\(\theta_2+\iota=(1+2\theta_2)/4<\varrho<1-\theta_2\).
\item \emph{Bands.} With \(\lambda_i=L^{s_i}\) and exclusion modulus
\(N\), the bands of \cite[Definition~2.1]{kcb} are the \({\cal P}_i\)
above. For fixed separated exponents in the strip,
\(\lambda_{i+1}/\lambda_i\to\infty\), \(\lambda_K<L^{\theta_2}\), and
\(\lambda_1\) exceeds every fixed multiple of \(\log L\). Their
\(\lambda_i\) may depend on \(N\), and their bound is uniform over
the admissible families. It therefore applies also to the microbands
of Section~\ref{sec:bands} taken from nonadjacent cells, whose
successive ratios tend to infinity.
\item \emph{Coefficients.} Before phases and characters the
coefficients of Section~\ref{sec:reflect} satisfy \(|\alpha_m|\le1\)
and \(|\beta_n|\le L\). The first vanishes unless \((m,N)=1\) and
\(P^-(m)>Z\), where \(Z\ge\exp(L^{2/3})\), their \(z\). The second
vanishes unless \((n,N)=1\). So their conditions (a) and (b) hold
with coefficient exponent one and \(\zeta_\beta=0\), and their \(F\)
is \(E+4-\zeta\). For their condition (d), \cite[Lemma~12.1]{kcb}
gives \(M^+\) for \(\mu(m)\ind_{P^-(m)>Z}\ind_{(m,N)=1}m^{iv}\) on
every interval in \((M_1,2M_1]\), with \(A_0+C\) in place of their
\(A_0\). Here \(Z=\exp(L^{3/4})\le\exp(L^{5/6})\), \(M_1\ge N^{1/6}\),
and the Mellin heights are \(L^{O(1)}\). A character \(\xi\) of
modulus at most \(L^{A_0}\), times the source character
\(\upsilon\bmod q\) with \(q\le L^C\), agrees on integers prime to
\(N\) with a character modulo \(N\kappa\), \(\kappa\le L^{A_0+C}\).
So \(M^+\) gives their condition \(M\) for the coefficient twisted by
\(\upsilon\) \cite[Definitions~2.4 and~10.8]{kcb}.
\item \emph{Marks.} Under the half-plane, \cite[Lemma~2.3]{kcb} gives
their hypothesis \(P(N;A_0,A_1;\lambda_1)\) for
\((A_1+4)(1-\beta_1)^{-1}\log L\le\lambda_1\le L^{\theta_2}\), with
\(\beta_1=15/16\) at \(\beta_0=7/8\). This range contains
\(\lambda_1=L^{s_1}\).
\item \emph{Lengths.} By \cite[Proposition~2.3]{guo} both long
variables exceed \(x^{1/5}/2\ge N^{1/6}\). Subdivide \(m\) and \(n\)
dyadically before Mellin separation. Each contributing sub-box \((M_1,2M_1]\times(M_2,2M_2]\) of a retained
rectangle meets the product range, which lies below \(N\), so
\(X=M_1M_2<N\). Also \(X>x/4\ge NL^{-B_{\rm mesh}}/8\), since
\(2x\ge NL^{-B_{\rm mesh}}\) on a retained dyad. Thus
\(NL^{-\gamma_0-1}\le X\le N\) with \(\gamma_0=B_{\rm mesh}\). Their
bound requires \(1\le\gamma_0\le3A_0-1\), where \(A_0>F+1\). This
holds when \(E\ge B_{\rm mesh}/3\).
\end{enumerate}
The choices in Sections~\ref{sec:square} and~\ref{sec:bands} are made
in the following order. Fix \(B_{\rm mesh}>A+10\) and the precision
\(D\) of Section~\ref{sec:bands}. Take \(E\ge D+2\), since the proof
of Lemma~\ref{lem:phases} uses the square at precision \(D+2\), and
\(E\ge B_{\rm mesh}/3\). Fix the strip, \(\theta_2\), \(\zeta\),
\(\varrho\) and \(\iota\) as above. Then choose \(K\) with
\(\iota K>2(E+4-\zeta)+\varrho\), their condition (10.3) on \(k\).
Take \(\gamma_0=B_{\rm mesh}\), and let the mark exponent be the
maximum of their \(B_0\) and \((A_1+4)/(1-\beta_1)\) for these
choices. For large \(N\), \(\lambda_1=L^{s_1}\) exceeds this exponent
times \(\log L\). The implied constant depends only on the parameters
of \cite[(2.2)]{kcb}, the length exponent, the coefficient exponent,
\(E\), \(K\) and \(\gamma_0\). It is therefore uniform in the box,
the source character, the phases, the product dyad and the exponents
in the strip, as Lemma~\ref{lem:phases} requires. For the shorter
Vaughan lengths \(U=V=x^\sigma\) mentioned in Section~\ref{sec:typei},
take the length exponent \(\sigma/2\). Section~\ref{sec:bands} uses
strips of total width \(>c+3\delta\) for some \(\delta>0\), and the
strips of Lemma~\ref{lem:square} under (II) allow any total width
below \(1/2\). In this application their zero-free half-plane
\cite[Hypothesis~1.1]{kcb} enters through \cite[Lemmas~2.3
and~12.1]{kcb}, and \(\mathrm{QRH}(7/8)\) supplies it with
\(\beta_0=7/8\). This proves Lemma~\ref{lem:square} under (II).
\section{Choosing bands at a fixed height}\label{sec:bands}
Fix the endpoint mesh exponent \(B_{\rm mesh}>A+10\). For each \(k\) select
an endpoint giving its maximum and a sign \(b_k\), \(|b_k|\le1\),
realizing the absolute value of its sum. Restrict to compatible
\(k\). Incompatible pairs have no solutions. Round the endpoints
down on a common mesh of width \(h_{\rm m}=NL^{-B_{\rm mesh}}\).
Use a collar of width \(h_{\rm m}\) at \(N\) on both routes.
Under (II) use the same width at zero. Rounding and these fine
collars together cost
\[
  \ll L\sum_{k\le N^\theta}\left(\frac{h_{\rm m}}{k}+1\right)
       \ll NL^{2-B_{\rm mesh}}+N^\theta L .
\]
Under (I) choose \(c<c'<c_0<1/10\) and discard instead
\(p\le H_{\rm left}=NL^{-c'}\). For each compatible \(k\) the
CRT gives one reduced class modulo \(m_k\le N^\theta L^C\).
By Brun--Titchmarsh the interval has log mass
\(O_\theta(H_{\rm left}/\var(m_k))\), since \(\log p\le L\)
and \(\log(H_{\rm left}/m_k)\gg_\theta L\)
\cite[Theorem 20.1]{kouk}. Positivity gives the same upper
bound at a shorter prefix. Summing over the chosen moduli absorbs this in
the relative term of \eqref{eq:J}. A retained dyad has
\(2x\ge H_{\rm left}\), so \(N/X\le C_{\rm box}L^{c'}\le
2L^{c_0}\) for all sufficiently large \(N\). Here \(C_{\rm box}\)
depends only on the fixed rectangle constants.
Group by rounded endpoint and \((q_k,a_k)\). There are
\(O(L^{B_{\rm mesh}+2C})\) groups. The source dyads \((x,2x]\) meeting the
remaining support have \(\sum x\ll N\). All selections in this
section can be made once at a given source dyad before assigning
its endpoint groups.

Take finitely many disjoint closed strips inside the open ranges
of Lemma~\ref{lem:square}, with total width \(>c+3\delta\) for
some \(\delta>0\). In (I) one strip suffices. In (II) start at
\(d_0=1/10\), iterate \(d_{i+1}=(d_i+1/2)/2\), then shorten a
finite number of the resulting strips at both ends. Their original
widths sum to \(2/5\). To use the additional range, include a
shortened strip in \((e,1/10)\), choosing \(e\) first. The total
width is always \(<1/2\).

\begin{lemma}\label{lem:phases}
For each fixed precision there is a choice of thin prime bands
at every sufficiently large block height with the following
property. Each possible exact hit/miss pattern of an integer
\(v\) either supplies a tuple satisfying \eqref{eq:square} at
that precision, or forces the absence of all primes of a union
\({\cal U}\) of bands with
\(\sum_{r\in{\cal U}}1/r>(c+\delta)\log l\).
There are at most \(l\) exact patterns. The latter alternatives
can be covered by \(O(l^{\delta/2})\) such avoidance conditions.
\end{lemma}

\begin{proof}
Fix \(D\) and in each strip choose \(K\) at precision \(D+2\).
Subdivide each strip into a fixed number of equal cells, so fine
that deleting \(2(K-1)\) cells in each strip together loses width
less than \(\delta/2\). In a cell with left endpoint \(u\) use
all complete microbands whose logarithmic endpoints are
\(2^{j+\omega}l^u,2^{j+1+\omega}l^u\), with \(j\ge0\). Choose
independent phases \(\omega\) uniformly in \([0,1]\), one per
cell. Each strip loses only \(O(1/\log l)\) width from truncation.

For any \(K\) nonadjacent cells in one strip, define the bad-set
indicator of the exponent vector to be one if some permitted
box, character, phase or product dyad violates \eqref{eq:square}
with constant one at precision \(D\). The bound at \(D+2\) is uniform in these ancillary parameters, so
the indicator tends to zero at each fixed interior vector. It is measurable, since the bands at a
fixed height change at only finitely many prime thresholds.
Bounded convergence makes its integral \(o(1)\). This applies
along any sequence of permitted \((N,x)\), hence uniformly over
the permitted block choices. Writing \(d_l=\log2/\log l\),
integration in the independent phases shows that the expected
number of bad grid tuples is at most \(d_l^{-K}\) times that
integral. Sum the normalized counts over the finitely many cell
tuples and choose phases giving \(o(1)\). The argument has used convergence at each fixed vector and a
finite sum of its phase integrals.

Call a cell well occupied when at least a fixed fraction
\(\eta_0>0\) of its microbands contain a prime divisor of \(v\).
Any \(K\) nonadjacent well-occupied cells give
\(\gg_{\eta_0}d_l^{-K}\) candidate tuples, one of which is good.
Select one deterministically from the hit pattern. Otherwise in
each strip at most \(2(K-1)\) cells are well occupied (select
alternate entries in the ordered list). Designate those cells
freely. In the others at most an \(\eta_0\)-fraction of bands
are hit. Specify just their locations and declare all the rest
vacant. With \(m_0\) total microbands, the number of such
specifications is at most a fixed constant times
\(\exp(m_0 H(\eta_0))\), where
\(H(v)=-v\log v-(1-v)\log(1-v)\).
Here \(m_0<(\log l)/(2\log2)\). By choosing \(\eta_0\) small
the count is \(O(l^{\delta/2})\) and the discarded hit width
is \(<\delta/2\). Mertens' estimate gives \(\log2+O(l^{-e'})\)
reciprocal mass per retained microband for some fixed \(e'>0\).
Removing the divisors of \(N\) costs \(o(1)\). The vacant
reciprocal mass exceeds \((c+\delta)\log l\).
Finally \(2^{m_0}\le l\) bounds all exact patterns.
\end{proof}

Write \(\omega_i(v)\) for the number of distinct factors in
selected band \(i\). An exact usable pattern has indicator
\[
  \Psi(v)\prod_{i=1}^K\ind_{\omega_i(v)>0},
       \qquad 0\le\Psi\le1,\qquad \Psi(av)=\Psi(v)\quad(a\in\Aff).
\]
Here \(\Psi\) involves only unselected microbands. Expand each
marked hit by assigning weight \(1/\omega_i(v)\) to each of
its primes. If \(v=a v'\) and no prime of \(a\) divides \(v'\),
the assigned weight is \(\prod_i(1+\omega_i(v'))^{-1}\).
Apply the pattern after imposing \(k\mid N-p\), to the quotient
\(v=(N-p)/k\). On terms with \(N-mn=ah,\ h>0\), the free
cofactor is \(h=k v'\). Up to the fixed sign \((-1)^K\) its
coefficient is
\begin{equation}\label{eq:cofactor}
 W(h)=f(h)\sum_{\substack{k\mid h\\k\ \mathrm{in\ group}}}
 b_k\,\Psi(h/k)\prod_i(1+\omega_i(h/k))^{-1},
               \qquad |W(h)|\le\tau(h).
\end{equation}
For M\"obius, removing \((a,h)=1\), and for either sign changing
the mark multiplicity when a marked prime repeats, only affects
numbers divisible by the square of a chosen band prime. Their
total cost before separation is \(O_{D}(NL^{-D})\).
Indeed their union on \([1,O(N)]\) has size
\(\ll N \exp(-l^{e'})+\exp(O(l^{1/2}))\).
H\"older and the bounds
\(\sum_{j\le 4N}\tau(j)^r\ll_r NL^{O_r(1)}\) absorb all divisor
multiplicities on source and complement, including possible
\(k\) sharing a mark. At fixed complement the selected product is
a divisor, with at most one tuple for that divisor since the
bands are disjoint. Thus the powers of the divisor weights here
are independent of \(K\). This also works on a separated rectangle
with positive cofactor. Set the cofactor weight zero for a
nonpositive complement before separating the source cutoff.

Within a group, character orthogonality resolves the source
residue, and \(\upsilon(mn)=\upsilon(m)\upsilon(n)\). Smooth the product
interval with collars of width \(x l^{-B'}\), taking \(B'\) large.
For sets of \(M_0\) consecutive source values the weighted error
is \(\ll N(M_0/N)^{1/2} L^{O(1)}\) by two applications of
Cauchy and the divisor moments. Mellin inversion separates
the product with a fixed-log height and log-power norm. The
unsifted prime powers cost \(O(N^{1/2+o(1)})\) including the
modulus multiplicity. Apply the sifted Vaughan identity before separation, using
\cite[Proposition 2.1]{lww} under (I) and
\cite[Proposition 2.3]{guo} at the cutoff of (II).
The small-prime error is \(N^{o(1)}\). The pointwise weights cost at most
\(N^{o(1)}\) on those terms. Its Type II term is precisely the
one in Lemma~\ref{lem:square}. Applying Cauchy at a product dyad
uses \(\sum_{1\le h\le N/Y}\tau(h)^2\ll (N/Y)L^3\). Thus it gives
\[
    \ll X (N/X)^{1/2} L^{3/2} l^{-D/2}.
\]
The factor \((N/X)^{1/2}\) is \(O(L^{c_0/2})\) under (I)
and \(O(L^{B_{\rm mesh}/2})\) under (II). Both are covered by
the prior choice of precision. The source groups, endpoint meshes, Mellin norms,
rectangles, mark dyads and exact patterns have total fixed-log
cost independent of \(K\) in its log exponent (there are
\(O_K(L)\) product dyads). Taking \(D\) large first proves
arbitrary absolute log precision on this term. For Type I
write each positive hit as one minus avoidance. Each pattern
then expands into at most \(2^{m_0}\le l\) signed avoidance tests.
\section{Counting exceptions in intersecting progressions}\label{sec:sieve}
We use the following elementary upper sieve also for the model rows.
A prime with no local condition can simply be omitted.
\begin{lemma}\label{lem:sieve}
In an interval of length \(X\), exclude \(\nu(r)\le2\) residues at
each prime \(r\le z\), where \(0\le\nu(r)<r\). If
\(D=X^{1/4}\) and \(z\le X^{1/64}\), the number of survivors is
\[
 \ll X\prod_{r\le z}(1-\nu(r)/r)+D^2(1+\log D)^2 .
\]
\end{lemma}
\begin{proof}
Write \(g(r)=\nu(r)/r,\ h(r)=g(r)/(1-g(r))\), multiplicatively
on squarefree integers. For prime product \(P_z\) the Selberg
quadratic form has main term \(X/G\), with
\(G=\sum_{d\mid P_z,\,d\le D}h(d)\). Indeed for upper weights
\(\lambda_1=1\) the form
\(\sum_{d,e}\lambda_d\lambda_e g([d,e])\) diagonalizes to
\(\sum_t h(t)^{-1}(\sum_{t\mid d}g(d)\lambda_d)^2\).
M\"obius inversion and Cauchy give the minimum \(1/G\), attained at
\[
 \lambda_d=\frac{\mu(d)}G\prod_{p\mid d}(1-g(p))^{-1}
       \sum_{\substack{t\le D/d,\,(t,d)=1\\t\mid P_z}} h(t).
\]
Their moduli are at most one, by adjoining all divisors of \(d\)
in the denominator. CRT costs at most
\(2^{\omega(d)+\omega(e)}\) in the count for a pair. Summing gives
the displayed remainder. In the full Euler product
\(G_\infty=\prod(1+h(r))\), weight \(h(d)/G_\infty\) makes the
prime indicators independent with means \(g(r)\). Thus
\(\E\log d\le2\sum_{p\le z}(\log p)/p\le4\log z+O(1)\).
Markov gives \(G\gg G_\infty\) with the stated cutoffs.
\end{proof}

Take a full source block of length \(O(x)\). Any endpoint in it is
bounded by the full block for the exceptional estimate. For a fixed
compatible pair let \(g=(k,q_k)\), \(q'=q_k/g\). For
\(v=(N-p)/k\) there is one residue \(v_0\bmod q'\). On writing
\(v=v_0+q'j\), the source \(p=N-kv_0-m_kj\) is in a reduced
class modulo \(m_k\). The \(j\)-interval has length \(O(X_k+1)\),
where \(X_k=x/m_k\). Since \(2x\ge NL^{-B_{\rm mesh}}\) on a
retained dyad and \(m_k\le N^\theta L^C\), we have
\(X_k\ge \tfrac12 N^{1-\theta}L^{-B_{\rm mesh}-C}\).
Sieve with \(z_k=X_k^{1/64}\). At \(r\le z_k,\ r\nmid m_k\),
exclude the zero of the source. In a vacant union \({\cal U}\)
exclude in addition the zero of \(v\). All these primes
eventually lie between \(q_k\) and \(z_k\) and are coprime to
\(N\). When \(r\nmid k\) the two roots are distinct, and when
\(r\mid k\) there is only the second root.
At \(2\) there is at most one exclusion. The product in
Lemma~\ref{lem:sieve} is exactly
\[
 \prod_{\substack{r\le z_k\\r\nmid m_k}}(1-1/r)
    \prod_{r\in{\cal U}}(1-g_k(r)),\qquad
 g_k(r)=
 \begin{cases}1/r&r\mid k,\\ 1/(r-1)&r\nmid k.\end{cases}
\]
The first factor is
\(O(m_k/(\var(m_k)\log z_k))\). The second is
\(O(l^{-c-\delta})\) on each exceptional alternative.
There are \(O(l^{\delta/2})\) alternatives, \(\log z_k\gg_\theta L\),
and \(\log p\le L\). Primes \(p\le z_k\) contribute at most \(z_k L\)
per alternative. The floor and small-prime errors, even after the
alternative count, are \(O_P(X_kL^{-P})\) for every fixed \(P\).
The contribution per \(k\) is consequently
\[
 \ll_{\theta,c}x L^{-c}/\var(m_k)+O_P((x/m_k)L^{-P}).
\]
Sum once per modulus per full block. Since \(\sum x\ll N\) and
\(\sum_{k\in\Dcal}1/m_k\ll L\), this gives the right side of
\eqref{eq:J}. In particular the number of endpoint groups never
multiplies the relative exceptional term.
\section{The signed convolution and the proof of Theorem A}\label{sec:typei}
We keep the long variables at the original \(x^{1/5}\) cutoff to
show explicitly how every \(\theta<1\) is reached with the printed
band parameters. We first give the convolution estimate we need.
\begin{lemma}\label{lem:conv}
Suppose \(H=N^{1-o(1)}\), \(H\le O(N)\), \(|\alpha_k|\le1\),
\(\alpha_k=0\) for \(k>N^\theta\). For \(m\le N^{2/5+o(1)}\)
and an arbitrary interval \(I_m\subset[H,2H]\), put
\(F(v)=\sum_{kd=v}\alpha_k\lambda(d)\). Then
\[
 \sum_m\max_{(a,m)=1}\left|\sum_{v\in I_m,\,v\equiv a\ (m)}F(v)\right|
      \ll_{A,\theta} H L^{-A}.
\]
\end{lemma}
\begin{proof}
We use Bombieri--Vinogradov for \(\mu\) on reduced progressions
with prefix maxima \cite[(3.1)]{lww}. To obtain the raw estimate for \(\lambda\) at a strict half level,
write \(\lambda(n)=\sum_{\ell^2d=n}\mu(d)\). For \(\ell\le L^J\)
apply the M\"obius estimate at length \(T/\ell^2\), with the inverse of \(\ell^2\)
in the residue. For \(\ell>L^J\) the sum of the trivial progression
bounds is \(O(TL^{1-J}+Q\sqrt T)\) over \(q\le Q\le T^{1/2-\delta}\).
The same argument and ordinary Siegel--Walfisz give the
small-modulus raw estimate for \(\lambda\). In the convolution,
\(k\le N^{1/40}\) is handled by fixing \(k\), since
\(H/k\ge N^{39/40-o(1)}\). Summing the resulting lengths costs
\(O(L)\).

For larger \(k\) both variables have polynomial length, the
second at least \(N^{1-\theta-o(1)}\). Tile both dyadic ranges
by multiplicative intervals of ratio \(1+L^{-J}\), allowing
extension of a terminal box past the original support and using
the original cutoff in \(\alpha\). The union of boxes intersecting
an endpoint in the product variable lies in a collar of length
\(O(HL^{-J})\). To count divisors in a reduced residue modulo \(m\), fix the
smaller factor in the hyperbola bound and invert it modulo \(m\).
Summing the lengths and floors gives \(O((HL^{-J}/m)L+\sqrt H)\). The total over \(m\) is \(O(H L^{2-J}+N^{9/10+o(1)})\).
For the boxes wholly inside \(I_m\) take the triangle inequality
over the fixed bank of boxes. This permits different endpoints
at different \(m\).

Use the convolution theorem of Bombieri--Friedlander--Iwaniec
\cite[Theorem 0(b), pp.~206, 212]{bfi} on each such box at length
\(\asymp H\). Both variables have a fixed positive power margin,
and the modulus ceiling is strictly below the half level.
Its Siegel--Walfisz condition (A2) measures the discrepancy
for \(\beta=\lambda\,\ind_I\) at length \(T\) in a reduced
progression. It imposes \((n,d)=1\) in both sums, for every \(d\).
The allowed loss is \(\tau(d)^{O(1)}\). For a small modulus
\(q\le L^E\) use
\[
 \lambda(n)\ind_{(n,d)=1}
 =\sum_{\substack{e\mid n\\e\mid\rad(d)}}\lambda(n/e),
 \qquad \prod_{p\mid d}(1+p^{-1/2})\le\tau(d)^2.
\]
At \(e\le\sqrt T\) use the raw Siegel--Walfisz estimate at both
endpoints. The tail is \(O(T^{3/4}\tau(d)^2)\).
Use \(dq\) in place of \(d\) for the principal sum, absorbing the
fixed-log factor in the precision. For \(q>L^E\) the two trivial
bounds are \(O(T/q+1)\) and \(O(T/\var(q))\).
As \(\|\beta\|_2\sqrt T\gg L^{-J/2}T\) on these boxes, the
required bound follows, first choosing \(E\) and then the
small-modulus precision. The norm inequality has an absolute
implied constant. This verifies the hypothesis in its uniform
coprime form. A direct use with \(\beta=\mu\,\ind_I\) has the
same norm lower bound with an implied constant, since
\(\sum_{n\in I}\mu^2(n)=6|I|/\pi^2+O(\sqrt T)\).
Its analogue of (A2) uses
\(\mu(n)\ind_{(n,d)=1}=\sum_{e\mid n,\,e\mid d^\infty}\mu(n/e)\)
and \(\prod_{p\mid d}(1-p^{-1/2})^{-1}\le\tau(d)^2\).
Theorem 0(b) gives \(O_{A'}(H L^{-A'})\) for the
sum of reduced-class discrepancies on a box. The fixed-log number
of boxes is paid by increasing \(A'\).

For the raw principal mean we need the uniform estimate
\[
 \sum_{\substack{n\in I\\(n,m)=1}}\lambda(n)\ll_A T L^{-A}
       \qquad (m\le N,\ T\ge N^{\delta_1},\ \delta_1>0\ \text{fixed}).
\]
In the same divisor expansion the harmonic mass at \(e\le\sqrt T\)
is \(O(m/\var(m))\). The tail is
\(O(T^{3/4}\prod_{p\mid m}(1+p^{-1/2}))\).
The product is \(\exp(O(\sqrt L))=N^{o(1)}\), by considering the
smallest primes first. The ordinary Liouville prime number theorem
with arbitrary log precision now suffices. Sum with
\(\sum_k1/k,\sum_m1/\var(m)\ll L\), or over the same finite boxes.
This proves the lemma.
\end{proof}

In a Type I term the rough outer Vaughan product \(Q_1\) is at most
\(x^{2/5}\). Its coefficient is \(O(L)\). The inner source weight
is one or a logarithm, removed by partial summation using
\(\log j=\log(Q_1j)-\log Q_1\). Thus the additional endpoints
can be taken in the product variable. Terms with \((Q_1,N)>1\)
are negligible by the nonunit deletion in Section~\ref{sec:square}.
For M\"obius use
\[
 \mu(n)=\lambda(n)\sum_{\ell^2\mid n}\mu(\ell).
\]
Truncate \(\ell\le L^J\). The set with any larger square divisor has
size \(O(NL^{-J})\). Divisor moments bound the weighted error
to the desired precision on increasing \(J\). For Liouville set
\(\ell=1\). While the source is still sifted, \(\ell\) sharing a prime
with \(N\) contributes zero, because that prime is below \(Z\).

Require the source inner variable to be odd. Expand its remaining
presieve into divisors \(r\) of the odd primes \(\le Z\), and
expand a passive avoidance condition on the quotient into divisors
\(d\) of its prime union. Both are squarefree. Truncate each
inclusion--exclusion after \(R_0=\lceil C_1\log L\rceil\) factors.
The pointwise error is bounded by \(2^{\omega(j)}
\ind_{\omega(j)>R_0}\) in the tested integer \(j\). All multiplicities
are bounded by fixed powers of \(\tau\) on source and complement,
including the outer variable, \(\ell\), and the number of \(k\).
Using \(\ind_{\omega(j)>R_0}\le \exp(\omega(j)-R_0)\)
and divisor moments therefore bounds the total remainder by
\(NL^{-A'}\) for any prescribed \(A'\). In particular no floor
error is multiplied by both \(N^\theta\) and \(N^{2/5}\).
The retained \(r,d\) are \(N^{o(1)}\). Their harmonic masses
are bounded by fixed log powers by the Euler products.

Set \(g=(r,N)\), \(j_0=(kd,\ell^2)\),
\(D_0=d\ell^2/j_0\). The multiple required in the complement is
\([kd,\ell^2]=kD_0\). Fix \(d,\ell,j_0,g\) before summing over the
progression modulus. As \((kD_0,g)=1\) we can write the complement
uniquely as \(gD_0kv\). Indeed it is already divisible by \(g\)
since the source is a multiple of \(Q_1r\). Modulo \(Q_1r/g\)
the product \(u=kv\) must be \((N/g)D_0^{-1}\), and modulo two
it is odd. If \(D_0\) is noninvertible at an odd prime of that
modulus the intersection is empty because \(N/g\) is a unit there.
The residue is consequently reduced modulo \(m=2Q_1r/g\).
Each \(m\) recovers \(Q_1\) as the rough part of \(m/2\) and
\(r/g\) as the small-prime part. The coefficient
\(\alpha_k=b_k\lambda(k)\ind_{(kd,\ell^2)=j_0}\) is independent
of this modulus. Factors \(\lambda(gD_0)\) are constants.

The source class is a periodic condition on \(N-gD_0u\bmod q\).
Partition \(u\) by \(b\bmod q\), keeping the allowed classes. Write
\(h=(b,q),\ h_1=(k,q)\). One must have \(h_1\mid h\).
Writing \(h=h_1h_2,\ k=h_1k_1\) gives
\((k_1,q/h_1)=1,\ (v,q/h_1)=h_2\). Hence \(v=h_2v_1\).
A nonempty intersection needs \((h,m)=1\). After division by \(h\)
the product \(k_1v_1\) lies in the intersection of two reduced
classes, hence one reduced class modulo \([m,q/h]\) if compatible.
Conversely that class and \((k_1,q/h_1)=1\) recover the original
pairs. Keep the latter restriction in the first coefficient.
The sign of the second is \(\lambda(h_2)\lambda(v_1)\).
At most \(\tau(q)\) choices of \(m\) give a specified least
common multiple. All the extra \(q,j_0\) partitions have only
fixed-log cost.

Put \(H_1=N/(gD_0h)\). The retained interval for the divided
product lies between \(H_1/L^{B_{\rm mesh}}\) and \(H_1\), both \(N^{1-o(1)}\). Apply Lemma~\ref{lem:conv} on dyads whose
length parameters sum to \(O(H_1)\) and the modulus ceiling
is \(N^{2/5+o(1)}\). Sum these lengths with \(D_0\ge d\),
\(\sum_{g\mid N}1/g\ll\log L\) and the harmonic bound for \(d\).
The fixed-log partition and coefficient costs are absorbed in the
precision. Alternatively with \(U=V=x^\sigma\) and
\(4\sigma<1-\theta\) one may fix \(k\) here and use Liouville
Bombieri--Vinogradov directly at the residual length
\(\ge N^{1-\theta-o(1)}\). This proves arbitrary absolute log
precision for Type I. Combining the two types with the
exceptional bound proves \eqref{eq:J}.
Finally the \(k=1\) estimate, first at \(q=1\) and then at
\(q=q_k\) with precision \(>C+c+2\), bounds the two centring
terms at the same endpoints. This completes Theorem~\ref{th:A}.
\section{Parity among the squarefree rough complements}\label{sec:rough}
For \(z=\exp(L^t)\) define
\[
 V_N(z)=\prod_{\substack{r\le z\\r\nmid N}}
             \left(1-\frac1{r-1}\right),\qquad
 C_N(z)=\prod_{\substack{r>z\\r\nmid N}}
             \left(1-\frac1{r(r-1)}\right).
\]
All factors are over primes. Excluding the prime two is automatic.
Relative to \(\prod_{2<r\le z}(1-1/r)\), the additional product
in a lower bound for \(V_N(z)\) is bounded below by
\(\prod_{r>2}(1-1/(r-1)^2)>0\). In particular
\(V_N(z)\gg1/\log(2z)\), uniformly in \(N\).

At the fixed shift \(p+2\), L\"u, Wang and Wu prove that both
signs of \(\mu(p+2)\) have density \(1/2\) among primes with
\(p+2\) squarefree \cite[Theorem 2]{lww}.
At the reflected shift, Guo's Theorem D under H1 and
H2\(^{\prime}\) gives a main term
\(\tfrac12 V_N(z)C_N(z)\pi(N)\) for each M\"obius sign, with
error \(O_t(V_N(z)\pi(N)/\sqrt{\log\log N})\) when \(z=\exp(L^t)\)
and \(0\le t<1/2\). Here \(N\) is even and we take \(x=h=N\),
\(\varepsilon=-1\) in that theorem \cite[Theorem D]{guo}. Uniformly
for \(y<N\), ordinary prime distribution gives
\begin{equation}\label{eq:roughmass}
 \sum_{\substack{p\le y\\P^-(N-p)>z}}\mu^2(N-p)\log p
       = y V_N(z) C_N(z)+O_{A,t}(NL^{-A})
       \qquad(0\le t<1).
\end{equation}
Apart from \(p\mid N\), require \(p\not\equiv N\bmod r\) for
\(r\le z,\ r\nmid N\), and \(p\not\equiv N\bmod r^2\) for
\(z<r\le L^J,\ r\nmid N\). The original omitted primes divide
\(N\) and have total log weight at most \(L\). Squares with prime
factor exceeding \(\max(z,L^J)\) cost at most
\(L\sum_{j>L^J}N/j^2\ll NL^{1-J}\) on the full interval.
Use the two consecutive Bonferroni truncations of depth
\(\asymp C_A\log L\). Each retained divisor has a unique choice of
local exponents, is \(N^{o(1)}\), and tests one reduced class.
Prime Bombieri--Vinogradov with prefix maxima
\cite[Theorem 18.9]{kouk} thus sums the progression errors to
\(O_A(NL^{-A})\). In the main term the sum of local forbidden
probabilities is \(O(\log L)\). Its first omitted factorial
moment bounds the two product truncations to the same precision.
Restoring the square-product tail costs \(O(N/L^J)\).
This proves \eqref{eq:roughmass}. For \(t>0\),
\(C_N(z)=1+O(1/z)\). At \(t=0\), \(z=\exp(1)\) and \(V_N(z)=1\).
On \(N=2^\nu\), for example, the class \(p\equiv N\bmod9\)
already removes log mass \((1/6+o(1))N\).

For the signed numerator at \(k=1\) one has
\begin{equation}\label{eq:roughsign}
 \max_{y<N}\left|\sum_{\substack{p\le y\\P^-(N-p)>z}}
           f(N-p)\log p\right|
      \ll NV_N(z)L^{-c}+O_A(NL^{-A})
\end{equation}
in the ranges of Corollary~\ref{cor:par} for either route. To see this, choose
the marking strips strictly above \(t\), with a fixed margin.
Their total available width is \(1/5-\max(1/10,t)\) in (I)
and \(1/2-t\) in (II). A finite truncation of the strips in
Section~\ref{sec:bands}, intersected with \((t,1/2)\), realizes
any strictly smaller width. Use the additional avoidance
of \(r\le z,\ r\nmid N\) in three places. In \eqref{eq:cofactor}
it is a function of \(h\), since no mark meets those primes.
In Type I adjoin the primes to the union for \(d\). Their
reciprocal mass is at most \(t\log L+O(1)\) and their truncated
products are \(N^{o(1)}\). In the exceptional sieve their
distinct second roots, disjoint from the vacant bands, multiply
the product by exactly \(V_N(z)\). On the left collar of (I), sieve an interval of length
\(H_{\rm left}=NL^{-c'}\) up to \(H_{\rm left}^{1/64}\) as in
Lemma~\ref{lem:sieve}. At every \(r\le z,\ r\nmid N\), the two
distinct roots for \(p\) and \(N-p\) supply the factor \(V_N(z)\)
relative to the ordinary prime sieve. Since
\(\log H_{\rm left}\asymp L\), its log mass is
\(O(H_{\rm left}V_N(z)+NL^{-A})\). The floor error and the primes
below the sifting limit fit the absolute term. The fine collars
on either route fit it by the choice of \(B_{\rm mesh}\). The finite set \(p\mid N\) is harmless.
At \(t=0\) only \(p=2\) can fail the roughness test.

On the population counted by \eqref{eq:roughmass}, \(\mu\)
is even parity minus odd parity. The log-weighted proportion
now follows by taking \(y=N-1\), since \(C_N(z)\gg1\).
For counting measure the denominator is at least its log mass
divided by \(L\). Above \(\sqrt N\), the supremum and total variation of
\(1/\log p\) are each \(O(1/L)\). Partial summation in
\eqref{eq:roughsign} therefore bounds the signed count by
\(O(NV_N(z)L^{-c-1}+NL^{-A})\), and the smaller primes have
total count \(O(\sqrt N)\). This proves the corollary.

For a fixed \(1/3\le\eta<1\) existence of a squarefree odd-parity
complement whose least factor exceeds \(N^\eta\) is equivalent,
for sufficiently large even \(N\), to a Goldbach representation.
Three such factors cannot fit below \(N\), and in a Goldbach pair
one may choose the larger prime as complement. There is a
precise limitation of the sieve information in this observation.
For the elementary presieve \eqref{eq:simple}, the row
\(b_n(1+\lambda(n)\ind_{P^-(n)>\exp(\sqrt L)})\) has ordinary
divisor data at every fixed level below one, by the signed
calculation in Lemma~\ref{lem:local} below. It agrees with
\(b\) at every value carrying a fixed band below this cutoff,
and has zero weight on every odd-parity value above it.
Thus ordinary divisor data and the values on those marked
integers alone cannot force the existence of a squarefree
odd-parity complement with \(P^-(N-p)>\exp(\sqrt L)\).
\section{A sequence with random signs on squarefree products of marking primes}\label{sec:random}
Write \({\cal M}(z)=\prod_{p\le z}(1-1/p)\). In this section use
the simpler presieve
\begin{equation}\label{eq:simple}
 w_0=\exp(L^{1/25}),\qquad
 b_n={\cal M}(w_0)^{-1}\ind_{P^-(N-n)>w_0}.
\end{equation}
Its supremum is \(O(L^{1/25})\). We will repeatedly use the
following elementary form of the signed sieve.
\begin{lemma}\label{lem:local}
Let \(X\ge N^\delta,\ X\le O(N)\) for fixed \(\delta>0\).
Impose on \(v\le X\), at primes \(\le z_0\), a zero-residue
exclusion, a single nonzero-residue exclusion, or both, with
\( (\log z_0)\log L=o(L)\) and \(z_0^{O(\log L)}=N^{o(1)}\).
One can also impose \((v,D)=1\) for \(D\le N^{O(1)}\).
The sum of \(\lambda(v)\) or \(\mu(v)\) among survivors in an
arbitrary interval is \(O_{A,\delta}(X L^{-A})\) for every fixed
\(A\), uniformly over the exclusions. A fixed residue condition
modulo \(q\le L^C\) is allowed, with constants also depending on
\(C\). Without a sign the main term is interval length times the
product of the local surviving fractions, to absolute error
\(O_{A,\delta}(XL^{-A})\). For that formula in an additional
progression take its length and the local fractions conditional
on the progression.
\end{lemma}
\begin{proof}
Discard primes of \(D\) above \(L^J\) from the gcd condition at
cost \(O(X L^{1-J})\). There are \(O(L)\) of them. For M\"obius
write \(\mu(v)=\lambda(v)\sum_{\ell^2\mid v}\mu(\ell)\), discarding
\(\ell>L^J\) at cost \(O(X/L^J)\). On writing \(v=\ell^2j\) the
constant tests either give zero or disappear. For Liouville
take \(\ell=1\). Use the two consecutive Bonferroni bounds on
violations of the remaining prime conditions, to depth
\(R=\lceil H\log L\rceil\). The actual difference is bounded in
absolute value by the unsigned first omitted term. For each
squarefree product the choices of at most two residues per prime
give at most \(2^{R+1}\) progressions. Their floor errors in
total are \(N^{o(1)}\). Their main terms are bounded at the first
omitted level by
\((X/\ell^2)(O(\log L))^{R+1}/(R+1)!\).
Choose \(H\) for the desired precision. This also proves the
unsigned assertion by applying the same bounds to independent
local events. Gcd factors discarded above \(L^J\) have the
same negligible harmonic tail in the product.

For a retained signed term call \(l_0\) the product of primes
where the zero residue was selected and \(r_0\) the product of
the other selections. Put \(j=l_0u\). The sign factors and \(u\)
is in one reduced class modulo \(r_0\). At fixed \(\ell,l_0\)
each \(r_0\) occurs at most once. Its size is \(N^{o(1)}\)
at length \(X/(\ell^2l_0)\ge N^{\delta-o(1)}\), so raw Liouville
Bombieri--Vinogradov applies, uniformly in the two endpoints.
The harmonic sums over \(\ell^2,l_0\) cost fixed log powers.
For an extra residue test, partition \(u\bmod q\) and divide out
its gcd with \(q\). Each compatible intersection at \(r_0\) gives
one reduced class modulo an lcm with \(r_0\).
There are at most \(\tau(q)\) preimages of a fixed lcm and
\(O(q^2)\) elementary choices. Raising the precision pays
for them. For the unsigned formula in a progression, a local
constant test may kill the entire progression. The same CRT
calculation otherwise gives its conditional local probabilities.
\end{proof}

First fix \(0<u_0<u_1<1\). Let \(W\) consist of the primes not dividing \(N\) in
\((\exp(L^{u_0}),\exp(L^{u_1})]\). Let \(n_W\) be the product
of the distinct primes of \(W\) dividing \(n\). Put
\(w=u_1-u_0,\ V_W=\prod_{p\in W}(1-1/p)=L^{-w}(1+o(1))\).
Independently choose equiprobable signs \(c(g)\) for the
nontrivial squarefree \(W\)-products \(g\), and set \(c(1)=1\).
Use the row
\[
      a_n=b_n(1+\mu(n)c(n_W)),\qquad a_p=0\quad(p\in W).
\]
For primes outside \(W\) the first formula already gives zero.
The patch at primes costs \(N^{o(1)}\) even in divisor-weighted
sums. The cap is two.

\paragraph{Ordinary divisor data.}
When \(d\le N^\theta\) has any squared prime factor, the unpatched perturbation vanishes on its multiples.
For squarefree \(d\), factor a squarefree multiple as
\(n=d g m\) with \((d,gm)=1,\ g\) a squarefree \(W\)-product and
\(m_W=1\). The sign depending on \(W\) is constant when \(d,g\)
are fixed. With \(dg\le N^{(1+\theta)/2}\) apply
Lemma~\ref{lem:local} to \(\mu(m)\) and the indicated presieve
and coprimalities, at length \(N/(dg)\). The harmonic mass of \(g\)
is \(L^{O(1)}\). For the omitted \(g>N^{(1-\theta)/2}\), Rankin
with exponent \(1/L^{u_1}\) bounds the harmonic tail by
\(\exp(-c_\theta L^{1-u_1})L^{O(1)}\), since
\(p^{1/L^{u_1}}\le e\) in \(W\). The full count per \(g\) is
at most \(N/(dg)\). This yields
\(O_A((N/d)L^{-A})\) per \(d\), for every sign choice. The
fixed divisor weights in \eqref{eq:ordinary} sum against \(1/d\)
to a fixed power of \(L\).

\paragraph{Summation over marks.}
Take any \(K\ge1\) disjoint intervals of consecutive primes of
\(W\), and let \(\Aff\) be their rectangular product. A unit-weight
marked sum is
\begin{equation}\label{eq:marktest}
 \sum_{\substack{n\in I\\n\equiv e\ (q)}}(a_n-b_n)
        \sum_{\substack{a\in\Aff\\a\mid n}} H(n/a),
        \qquad q\le L^C,\quad |H(h)|\le\tau(h).
\end{equation}
On writing \(n=ah\), a nonzero unpatched term has \(h\) squarefree
and \((a,h)=1\). Its sign is \((-1)^K\mu(h)c(a h_W)\). At fixed
\(h\), distinct \(a\)'s yield distinct nonconstant signs. The
sum over \(a\) has coefficient square sum at most
\(O(L^{2/25}N/h)\). For independent signs the bound
\(\Pr(|\sum t_i c_i|>v\|t\|_2)\le2e^{-v^2/2}\)
follows by multiplying the exponential moments
\(\cosh u\le e^{u^2/2}\). Take \(v=L\) and a union bound over
\(h,I,q,e\) and all band endpoints. The logarithm of their
number is \(O(L+K L^{u_1}+C\log L)\).
For a successful choice sum the absolute values times \(\tau(h)\),
using \(h<N\exp(-K L^{u_0})\) and
\(\sum_{h\le T}\tau(h)/\sqrt h\ll\sqrt T\log(2T)\).
Thus \eqref{eq:marktest} is
\(O(NL^3\exp(-K L^{u_0}/2))+N^{o(1)}\), simultaneously for
every \(H\), including one chosen after the signs. The same
estimate holds with \(f(n)\) in the summand, because on unpatched
squarefree terms \(f(ah)=(-1)^K f(h)\). This also
controls smooth weights of bounded variation in the product
of the marks, since at fixed \(h\) a product endpoint is an
interval endpoint for \(ah\).

\paragraph{Signed classes.}
Write \(X_k=N/k\). The baseline signed class sums are
\(O_A(X_kL^{-A})\) by Lemma~\ref{lem:local}, including
\((n/k,k)=1\) for \(\mu\) at squarefree \(k\). For either sign the unpatched perturbation multiplied by \(f(n)\)
equals \(b_n\mu^2(n)c(n_W)\).
The contribution with \((n/k)_W=1\) is \(c(k_W)M_k(I)\), where
\[
 M_k(I)=\sum_{\substack{n\in I,\,k\mid n\\(n/k)_W=1}}
                     b_n\mu^2(n).
\]
For residual \(W\)-product \(g\ne1\), only \((g,k)=1\) contributes.
The coefficient of \(c(k_Wg)\) is at most \(\|b\|_\infty X_k/g\).
The different \(g\)'s have distinct indices. Their total coefficient
square sum is \(\ll X_k^2 L^{2/25}\exp(-L^{u_0})\).
The same exponential-moment bound, over \(O(N^3)\) choices of \(k,I\),
therefore gives
\begin{equation}\label{eq:classrow}
 A_{f,k}(I)=c(k_W)M_k(I)+O_A(X_kL^{-A}).
\end{equation}
The same error holds if a small source class is imposed. It
only discards terms in the random part and is allowed in the
baseline calculation.

For precision we compute the local factors on \(m=n/k\) for the
main term \(M_k(I)\). At \(p\mid k\) the surviving fraction is
\(1-1/p\) because squarefreeness requires \(p\nmid m\), while
the source is automatically a unit there. For \(p\nmid k\)
the local fractions before presieve normalization are
\[
\begin{array}{ll}
p\le w_0,\ p\mid N & 1-1/p,\\
p\le w_0,\ p\nmid N,\ p\in W & 1-2/p,\\
p\le w_0,\ p\nmid N,\ p\notin W & 1-1/p-1/p^2,\\
p>w_0,\ p\in W & 1-1/p,\\
p>w_0,\ p\notin W & 1-1/p^2.
\end{array}
\]
In the third line, the excluded source root is nonzero, disjoint
from \(m\equiv0\bmod p^2\). In the first line the excluded zero
already removes squares. Multiply all factors by
\({\cal M}(w_0)^{-1}\). The order of the product divided by
\(V_W\) is between constant multiples of \((k/\var(k))^{-1}\)
and \(k/\var(k)\). At \(p\mid k\) the ratio to the corresponding
factor of \(V_W\) is \(1-1/p\), \(1\), or \((1-1/p)^{-1}\).
Away from \(k\) it is \(1+O(p^{-2})\). Both bounds are uniform,
including at \(p=2\). The CRT computation giving this product
uses the two-sided Bonferroni bounds in Lemma~\ref{lem:local},
with square tests through \(L^J\) at moduli \(p^2\).
The contribution of larger repeated primes is
\(O(X_k L^{1-J})\), including ones dividing \(k\).
Multiply by \(\|b\|_\infty\) and increase \(J\).
Consequently on \(|I|\ge NL^{-B}\),
\(M_k(I)=(|I|/k)L^{-w+o(1)}\), uniformly. On other intervals
positivity gives the same upper bound with \(N\) in place of
\(|I|\). For an extra compatible source class the length
becomes \(N/[k,q]\). The conditional local loss at primes of
\(q\) is at most \(O((q/\var(q))^{O(1)})\), counting the
parity prime separately. A forced square can make \(M_k=0\).
Thus the corresponding upper estimates have any exponent \(c<w\).
The lower estimate in \eqref{eq:classrow} concerns \(k\mid n\)
itself. At the full endpoint, uniformity in \(k\) gives raw
absolute mass \(NL^{-w+o(1)}\sum_{k\in\Dcal}1/k\) on any
nonempty subset \(\Dcal\) of the eligible moduli.

\paragraph{Centring on a complete dyad.}
For the full interval the scalar \(A_{f,1}\) is positive of
order \(NL^{-w+o(1)}\). In \((Q,2Q]\) there are
\(\gg Q/\log L\) eligible \(k\). For example, expand \(\mu^2(k)\)
through \(e^2\mid k\) and sieve \((k,N)=1\).
The error is \(O(\sqrt Q\,\tau(N))\) and the density is
\(\prod_{p\mid N}(1-1/p)\prod_{p\nmid N}(1-1/p^2)\).
Only \(O(QL^{-w+o(1)})\) integers avoid \(W\), by the same
one-residue Bonferroni calculation. Group the remaining eligible
\(k\) by \(g=k_W\) before choosing signs. A nontrivial group contains
at most \(2Qe^{-L^{u_0}}\) integers. Its multiplicity times \(c(g)\)
is now an independent summand. The exponential-moment bound shows
that, except on a set of probability at most
\(2\exp(-c e^{L^{u_0}}/(\log L)^2)\), at least a fixed positive
fraction of the eligible \(k\) have \(c(k_W)=-1\).
This holds simultaneously on all full polynomial dyads in a
fixed range, since their distinct endpoint cuts number \(O(N^2)\).
On these classes the centre has the opposite sign to the main
raw term. Equation~\eqref{eq:classrow} gives the lower bound
\(NL^{-w+o(1)}\) even at the full endpoint. Its upper bound with
interval maxima follows from \eqref{eq:classrow} and the dyadic
reciprocal-totient estimate.

Finally take \(u_1=1/2,\ u_0=1/\sqrt{\log L}\). Then
\(L^{u_0}=\exp(\sqrt{\log L})\) dominates every fixed power of
\(\log L\), and the concentration probabilities still permit all
the preceding unions. Every fixed marking band strictly between
exponents \(0\) and \(1/2\) is eventually included. A single family
of choices for all fixed parameter ranges follows by diagonalizing
over integer upper bounds for \(A,B,C,K\) and for
\(1/\alpha,1/(1-\theta)\), since the failure probability on each
finite list tends to zero. This proves Theorem~\ref{th:B}(i).
\section{A compensated Liouville perturbation}\label{sec:flip}
For the remaining constructions use \(w_1=\exp(\sqrt L)\),
\(P_{w_1}=\prod_{2<p\le w_1,\,p\nmid N}p\), and
\begin{equation}\label{eq:baseline}
 \begin{aligned}
 S=\Sg(N)&=2\prod_{p>2}\left(1-\frac1{(p-1)^2}\right)
                        \prod_{2<p\mid N}\frac{p-1}{p-2},\\
 K_{w_1}&=S\prod_{p\mid P_{w_1}}\frac{p-1}{p-2},\\
 b_n&=K_{w_1}\ind_{(n,N)=1}\ind_{(N-n,P_{w_1})=1}
                    \prod_{\substack{p\mid n\\p>w_1}}\frac{p-1}{p-2}.
 \end{aligned}
\end{equation}
Here \(1\ll S\ll\log L\). Combining the two products defining
\(K_{w_1}\) gives \(K_{w_1}\ll\sqrt L\), since the extra factors
at \(p\mid N\) above \(w_1\) have product \(1+O(L/w_1)\). The final product in
\(b_n\) is also \(1+O(L/w_1)\), uniformly. These facts follow
from Mertens and the bound \(O(L)\) on the number of prime divisors.

Fix \(1/2\le s<1\), and put
\[
 U=L^s\sqrt{1+S},\qquad Y=e^U,\qquad
 t_N=\frac{{\cal M}(Y^3)}{{\cal M}(Y)-{\cal M}(Y^3)} .
\]
Thus \(Y\ge w_1,\ U\log L=o(L)\) and \(t_N\to1/2\).
Define \(\psi(n)=(1+t_N)\ind_{P^-(n)>Y^3}
                    -t_N\ind_{P^-(n)>Y}\), and
\(a_n=b_n(1+\lambda(n)\psi(n))\). Set \(a_p=0\) also for primes
\(p\le Y^3\). Larger primes have \(\lambda(p)=-1,\ \psi(p)=1\).
The patch has divisor-weighted mass \(N^{o(1)}\), and
\(0\le a_n\le2b_n\) for all sufficiently large \(N\).

For both \(Z'=Y,Y^3\), any \(k\le2N^\theta\) coprime to \(N\)
with \(P^-(k)>Z'\), and any interval \(I\), we claim
\begin{equation}\label{eq:shell}
 \begin{aligned}
 \sum_{n\in I,\,k\mid n} b_n\ind_{P^-(n)>Z'}
     &=S\frac{|I|}{k}{\cal M}(Z')+O_A((N/k)L^{-A}),\\
 \sum_{n\in I,\,k\mid n} b_n\lambda(n)\ind_{P^-(n)>Z'}
     &\ll_A (N/k)L^{-A}.
 \end{aligned}
\end{equation}
If \(k\) has a prime \(\le Z'\) both sums vanish. For the first
line one can also impose squarefreeness when \(k\) is squarefree.
Indeed on \(v=n/k\le X=N/k\) exclude zero at every \(r\le Z'\).
At \(r\mid P_{w_1}\) exclude the additional distinct root \(N/k\).
Dropping the Euler tail in \(b_n\) and dropping \(r\mid N\) larger
than \(Z'\) costs \(O(K_{w_1}X L/w_1)\). Lemma~\ref{lem:local}
gives both estimates since
\(((r-1)/(r-2))(1-2/r)=1-1/r\). At a non-squarefree multiple
of squarefree \(k\) in the retained rough set, a prime \(p>Z'\)
divides both \(k\) and \(v\), or \(p^2\mid v\). The cost is at
most \(O(K_{w_1}X L/Z')\). This proves the claim. Without a
roughness test the same lemma (retaining \((v,k)=1\) for M\"obius)
gives
\begin{equation}\label{eq:base}
 \max_I\left|\sum_{n\in I,\,k\mid n} b_n f(n)\right|
        \ll_{A,\theta}(N/k)L^{-A}
\end{equation}
for squarefree eligible \(k\), including \(1\).

For the ordinary divisor data \(\lambda(n)\psi(n)\) uses the
second line of \eqref{eq:shell}, which applies to arbitrary
\(k\) coprime to \(N\). For \((k,N)>1\) the baseline vanishes
on multiples.
Summation with \(\tau(k)^B/k\) proves \eqref{eq:ordinary}.
For the signed scalar the unpatched perturbation is \(b_n\psi(n)\) if
\(f=\lambda\), and \(b_n\mu^2(n)\psi(n)\) if \(f=\mu\). Its main
term on every interval at \(k=1\) vanishes exactly since
\((1+t_N){\cal M}(Y^3)=t_N{\cal M}(Y)\).
For \(1<k\le Y\) the unpatched perturbation vanishes on multiples.
Summing their signed errors costs \(O_A(NL^{-A})\).

An additional source class with \(q\le L^C\) gives the compatible
interval length \(N/[q,k]\). In \eqref{eq:shell} dropping local
conditions at primes of \(q\) costs at most
\(O((q/\var(q))^2)\). At an odd prime with two roots,
\((1-2/p)^{-1}/(1-1/p)^{-2}=1+O(1/p^2)\), and the parity
prime has at most one root. An
incompatible local condition makes the relevant count zero.
At \(k=1\) the local corrections for \(Y,Y^3\) at \(q\) are
identical since every prime of \(q\) lies below \(Y\), so the
centred scalar in that class retains arbitrary precision.
For either shell, the unsigned perturbation in the class is
\(\ll (N/[q,k])(q/\var(q))^2 S/U+O_A((N/k)L^{-A})\).
Here \(S/U\ll L^{-s}\sqrt{\log L}\).
Together with \eqref{eq:base} in a small class this gives
\eqref{eq:J} for any \(c<1/2\), by summing at a larger precision.
An additional quotient roughness test at \(\exp(L^t)\), \(t<1/2\),
is already satisfied on the unpatched perturbation. Testing either sign on
the quotient uses \(\lambda(kv)=\lambda(k)\lambda(v)\) and the
same negligible square error on the rough support. For the
baseline it just adds zero exclusions to Lemma~\ref{lem:local}.
All fixed marking primes with exponent below \(1/2\) are \(<Y\)
eventually. Thus the unpatched perturbation is zero at each
of their multiples, even before summation over marks.

For a full polynomial dyad count \(k\) coprime to \(N\),
squarefree and with \(Y<P^-(k)\le Y^3\). Bonferroni for the
two single-root sieves, followed by subtraction, gives count
\[
 Q({\cal M}(Y)-{\cal M}(Y^3))+O_A(QL^{-A}).
\]
The square tail is
\(O(\sum_{Y<r\le\sqrt{2Q}}(Q/r^2+1))=O(Q/Y+\sqrt Q)\).
Primes \(r\mid N\) above \(Y\) cost \(O(QL/Y+L)\).
Both errors are absorbed on polynomial dyads. Consequently the reciprocal mass is \(\asymp1/U\).
Each such \(k\) sees only the negative shell. At the common full
endpoint its signed perturbation, for either sign, is
\(-t_N SN{\cal M}(Y)/k+O_A((N/k)L^{-A})\), apart from the
negligible patch. Thus the dyad costs \(\gg SN/U^2\).
Conversely for every dyad with \(Q\ge Y/2\) the reciprocal mass
of \(Y\)-rough moduli is \(O(1/U)\). Apply Lemma~\ref{lem:sieve}
with a single excluded root up to \(\min(Y,Q^{1/64})\),
whose logarithm is \(\gg U\). At \(Q<Y/2\) there are no such
moduli \(>1\). Positivity in \eqref{eq:shell} gives the upper
bound \(O(SN/U^2)\) for separate intervals, and
\eqref{eq:base} and the negligible scalar preserve the bounds
after centring. Finally
\(S/U^2=(S/(1+S))L^{-2s}\asymp L^{-2s}\), uniformly over all
large even targets. This proves Theorem~\ref{th:B}(ii).
\section{Fixed factor floors and the forcing statistic}\label{sec:forcing}
The fixed-floor profile gives the construction and the dyadic upper
bound. The lower bound and the forcing implication also use the
numerical and arithmetic comparison in Hypothesis~\ref{hyp:prof}. For positive lists \(\boldsymbol v\)
of length \(j\) and total \(t\) put
\[
 d\nu_{j,t}(\boldsymbol v)
   =\frac{dv_1\cdots dv_{j-1}}{j!\,v_1\cdots v_j},
 \qquad v_j=t-\sum_{i<j}v_i>0.
\]
For \(j=1\) the mass is \(1/t\). A squarefree integer \(n>1\)
has list \(\boldsymbol u(n)=(\log p/\log n)_{p\mid n}\).
For symmetric functions \(F\) on lists of total one define
\[
 R_iF(\boldsymbol s)
   =\sum_{j\ge1}(-1)^{ij}
        \int F(\boldsymbol s,\boldsymbol v)\,
                        d\nu_{j,1-\sum s_\ell}(\boldsymbol v),
       \qquad i=0,1 .
\]

\begin{lemma}[Fixed-floor profile]\label{lem:profile}
There exist constants \(\eta,\epsilon,\epsilon'>0\), with
\(\epsilon'<1/2\), and a symmetric real function \(F\) on finite
positive lists of total one. It is supported on \(\min u_i\ge\eta\),
is bounded and piecewise Lipschitz on finitely many polyhedral
pieces, and satisfies \(F((1))=-1\) and \(-1\le F\le3-\epsilon\).
For every finite list \(\boldsymbol s\) of positive coordinates with
\(\sum s_i\le1/2+\epsilon'\), including the empty list, one has
\(R_0F(\boldsymbol s)=0\). This includes points on the faces of
the pieces. In addition, \(R_1F(\varnothing)=0\).
\end{lemma}
\begin{proof}
Take the masked profile constructed in the proof of Theorem~3 of
\href{https://hexagonmath.org/2611.01251v1}{Hexagon 2611.01251v1},
Sections 13.1--13.2, for the row \(\alpha'=11/100\), after both signed
equations have been solved again with the masked columns. Divide its
deviation \(f\) from the baseline by \(|f((1))|\). The result \(F\) is
symmetric, vanishes on lists with a part below \(\eta=11/200\), and is
piecewise Lipschitz on fixed polytopes. It has prime value \(-1\), its
other values exceed \(-1\), and \(1+F\) is at most the cap of that row,
which is below four. For lists \(\boldsymbol s\) of total below \(1/2\)
the values \(R_0F(\boldsymbol s)\) vanish by the inversion of the
ordinary row there. The half-subsum mask makes them vanish also for
totals from \(1/2\) through \(1/2+\epsilon'\), for a fixed
\(\epsilon'>0\) smaller than its half-width. The scalar correction makes
\(R_1F(\varnothing)=0\) exactly.

That construction defines \(F\), and gives these identities, off
finitely many walls. Each wall has the form \(\sum_{i\in U}u_i=c\)
with \(0<c<1\). Let \({\cal W}\) be the set of these constants and of
the numbers \(1-c\), and put \(F=0\) on every list with a subsum in
\({\cal W}\). As \(1\notin{\cal W}\), such a subsum is never the whole
list. If \(\boldsymbol s\) has a subsum in \({\cal W}\), every
completion of \(\boldsymbol s\) now vanishes. Otherwise
\(\boldsymbol s\) lies off the walls, and a subsum in \({\cal W}\) of
a completion must use some residual coordinate. It cannot use all of
them, since the coordinates of \(\boldsymbol s\) that it omits would
then form a subsum \(1-c\in{\cal W}\) of \(\boldsymbol s\). With two
or more residual coordinates the completions with such a subsum form a
null set, and with one there are none. The list \((1)\) has no subsum
in \({\cal W}\). Hence \(R_0F(\boldsymbol s)=0\) in the stated range,
faces included, and \(R_1F(\varnothing)\) is unchanged. The function
stays symmetric, with the same support and values in
\([-1,3-\epsilon]\), and it is piecewise Lipschitz on the pieces cut
by finitely many further hyperplanes.
\end{proof}

Lemma~\ref{lem:lift} transfers these profile data to an arithmetic
row. Factor lists and masks occur in the construction of
Ford and Maynard \cite[Theorems 6.3--6.4]{fm}.
The reflected presieve in the proof below uses the transfer
method of \cite[Lemma 9.3]{hooley}.

\begin{lemma}\label{lem:lift}
Let \(F\) be as in Lemma~\ref{lem:profile}, and set
\(a_n=b_n(1+F(\boldsymbol u(n)))\) on squarefree \(n>1\) and
\(a_n=b_n\) elsewhere. Then \(a\) is prime-free, \(0\le a\le4b\),
\eqref{eq:ordinary} holds at \(D=N^{1/2}\), and
\(\max_I|A_{f,1}(I)|\ll_A NL^{-A}\) for both signs.
\end{lemma}
\begin{proof}
The cap and the prime condition follow from the values of \(F\).
Discard \(n<N^{1-\tau}\) for a small fixed \(\tau>0\), with
a total divisor-weighted error \(O(N^{1-\tau+o(1)})\), and
choose \(\tau\) so \(1/(2(1-\tau))<1/2+\epsilon'\).
Every factor on the remaining perturbation exceeds
\(N^\rho\) for a fixed \(0<\rho<(1-\tau)\eta\).
A contributing \(d\le\sqrt N\) is squarefree, coprime to \(N\)
and a product of such primes. At least one residual prime remains.
Delete large Euler factors in \eqref{eq:baseline} at relative
cost \(O(L/w_1)\). Residual primes dividing \(N\), or coinciding
with another prime or a pinned factor, cost
\(O(N^{1-\rho+o(1)})\) in the aggregate, because their products
have a prime divisor of \(N\) exceeding \(N^\rho\) or a square divisor
\(p^2\) with \(p>N^\rho\). All multiplicities, including divisor
weights and orderings, are \(N^{o(1)}\).

Pin the factors of \(d\). In each of the finitely many possible
lengths label the residual primes and divide by \(j!\). Keeping
all but one fixed, let \(P\) denote that residual variable and
\(v\) the product of the others, so \(n=dvP\). Its retained
length scale is polynomial and \(P\le N/(dv)\). Bracket the
source presieve by the two Bonferroni truncations through
\(H\log L\) factors of \(P_{w_1}\), of level \(N^{o(1)}\).
For each retained modulus the forbidden intersection is one
reduced residue of \(P\). The other factors are units at the
presieve primes. On each prime dyad apply prime
Bombieri--Vinogradov with endpoint maxima and partial summation.
At fixed other factors every polyhedral condition on
\(\boldsymbol u(dvP)\) cuts an interval or an empty set in
\(\log P\), and the weight on each such interval has bounded
variation uniformly. The error, summed over the presieve moduli,
is \(O_A((N/(dv))L^{-A})\) at arbitrary precision. Bracket signed
weights using the positive envelope for the difference. Its first
omitted density is at most
\((O(\log L))^{\lceil H\log L\rceil}/\lceil H\log L\rceil!\).
The product of the surviving local factors for the prime \(P\)
is \(\prod_{r\mid P_{w_1}}(1-1/(r-1))\). Multiplication by
\(K_{w_1}\) gives exactly \(S\). The finitely many orderings,
prime dyads and \(\sum_{d,v}\tau(d)^B/(dv)\) cost fixed log
powers, since the number of factors is bounded. Thus all these
operations are valid after summing the separate interval errors.

Replace each remaining residual prime by \(dt/\log t\) using the
prime number theorem with arbitrary log precision and the same
one-variable bounded-variation argument. Introduce
\(z=d\prod_{i=1}^j t_i\), \(v_i=\log t_i/\log z\). The Jacobian is
\[
 \frac{1}{j!}\prod_{i=1}^j\frac{dt_i}{\log t_i}
      =\frac{1}{d}\frac{dz}{\log z}\,
                  d\nu_{j,1-\log d/\log z}(\boldsymbol v).
\]
In logarithmic coordinates the
determinant for \(j-1\) free fractions and \(\log z\) is
\((\log z)^{j-1}\). The main term is therefore the integral of
\(S\,R_0F((\log p/\log z)_{p\mid d})\,dz/(d\,\log z)\)
over the retained interval. It vanishes by the ordinary margin.
For the global signed perturbation take \(d=1\), adding
\((-1)^j\) in each residual list. Its main term vanishes by
\(R_1F(\varnothing)=0\). Both signs agree on this support, and
the two signed baselines are negligible by \eqref{eq:base}.
\end{proof}

\subsection{Two reciprocal logarithms}
The upper dyadic estimate uses only the support and boundedness
of this perturbation and the scalar conclusion of
Lemma~\ref{lem:lift}. For \(n\ge N^{1-\tau}\) take \(\rho\)
as in its proof. A contributing \(k\mid n\) must be
\(N^\rho\)-rough. For such \(k\le 2N^\theta\), sieve \(v=n/k\)
up to \(X=N/k\) with \(z=\min(N^\rho/2,X^{1/64})\).
Exclude zero up to \(z\) and the distinct source root \(N/k\)
at \(r\mid P_{w_1}\). For large \(N\), \(w_1<z\) and these
primes avoid \(k\). By Lemma~\ref{lem:sieve}, the Euler product
after normalization is \(S{\cal M}(z)\), exactly as in
\eqref{eq:shell}. Its floor error is negligible. Hence
\begin{equation}\label{eq:fixedfloor}
 \sum_{\substack{k\mid n<N\\P^-(n)>N^\rho}} b_n
                       \ll_{\theta,\rho}\frac{SN}{kL}.
\end{equation}
When \(Q\ge N^\rho/2\), the one-root sieve to
\(\min(N^\rho/2,Q^{1/64})\) bounds the reciprocal mass of such
moduli in \((Q,2Q]\) by \(O_{\theta,\rho}(1/L)\). Smaller dyads
contain no eligible \(k>1\) above the floor.
The discarded small \(n\)'s cost \(O(N^{1-\tau+o(1)})\) after
summing all divisors. Now \eqref{eq:base}, the scalar estimate
and positivity in \eqref{eq:fixedfloor} give
\(E_f(Q)\ll_{\theta,\rho} SN/L^2\) on every dyad.
Summing gives \(O(SN/L)\) on the full initial range. On the
perturbation the fixed subpolynomial marks are absent for all
central \(n\).

\subsection{The common-endpoint comparison}
Let \(h=1/10000,\ \gamma=1/2-h\). For a function \(g\) on
\([0,1]\) let
\[
  D_{\boldsymbol u}g(0)=
       \sum_{J\subseteq\{1,\ldots,j\}}(-1)^{|J|}
                               g\!\left(\sum_{i\in J}u_i\right),
 \qquad
 {\cal V}(g)=\sum_{j\ge1}\int |D_{\boldsymbol u}g(0)|\,d\nu_{j,1}.
\]
For an integer use \(Dg(n)=\sum_{d\mid n}\mu(d)g(\log d/L)\).
The comparison input concerns the geometry of factor lists and
ordinary absolute moments of divisor sums.
\begin{hypothesis}[Cap-four profile comparison]\label{hyp:prof}
\begin{enumerate}
\item[(P1)] There is a fixed piecewise quadratic \(C^1\) spline \(g\),
odd about \(1/2\), supported in a compact subinterval of \((0,1)\),
equal to \(1/2-t\) for \(|t-1/2|\le h\), with
\(2{\cal V}(g)<0.999414938\).
\item[(P2)] At each positive fixed factor floor, the limiting upper
measures of squarefree prime-factor lists for the weights
\(La_n/(SN)\) are dominated by \(4\sum_j\nu_{j,1}\) on bounded
nonnegative continuous tests at that floor. The baseline has
measure \(\sum_j\nu_{j,1}\) there.
\item[(P3)] For \(v=a,b\) and the hinges \(H_z(t)=(z-t)_+\),
\[
 \lim_{\rho\downarrow0}\limsup_{2\mid N\to\infty}
 \sup_z \frac L{SN}\sum_{\substack{1<n<N\\P^-(n)\le N^\rho}}
 v_n\,|DH_z(n)|=0 .
\]
The supremum is over the compact range of corners of the profiles
used below.
\end{enumerate}
\end{hypothesis}

The spline bound is the numerical input in this comparison.
Pointwise \(a\le4b\) gives the fixed-floor domination for the
model, since the baseline calculation in Lemma~\ref{lem:lift}
also evaluates any fixed continuous shape test by approximation.
The same pointwise inequality transfers the baseline bound (P3) to
the model by positivity. For a genuine prime source the domination
in (P2) is a statement about limiting measures. We use it and the
small-factor estimate (P3) as arithmetic comparison hypotheses. In the following deductions \(a\) is either such a
prime row \(a_n=\Lambda(N-n)\), with the ordinary prime
distribution estimate, or a nonnegative model as in
Lemma~\ref{lem:lift}. Both have polylogarithmic pointwise bounds.

Put \(f_0(t)=(1/2-t-g(t))\ind_{t<1/2}\), supported on
\([0,\gamma]\). Set \(A_d=A_{\mu,d}([1,N))\),
\(G(a)=\sum_{1\le n<N}a_n\Lambda(n)\) and define
\begin{equation}\label{eq:BN}
 B_N(a)=\frac L{SN}\sum_{\substack{d\le N^\gamma\\(d,N)=1}}
     \mu(d)f_0(\log d/L)\left(A_d-\frac{A_1}{\var(d)}\right).
\end{equation}
We claim that under Hypothesis~\ref{hyp:prof},
\begin{equation}\label{eq:forcing}
 \limsup_{2\mid N\to\infty}
  \left|\frac{G(a)}{SN}-1+\frac{A_1}{N}+B_N(a)\right|
                                  \le 2{\cal V}(g).
\end{equation}

First the scalar multiplier has a uniform evaluation. For \(z\)
in any fixed compact subinterval of \((0,1)\),
\[
  \sum_{\substack{d<N^z\\(d,N)=1}}
       \frac{\mu(d)}{\var(d)}\log(N^z/d)=S+o(1).
\]
Indeed the series of \(\mu(d)\ind_{(d,N)=1}/\var(d)\) factors
as \(\zeta(1+s)^{-1}H_N(s)\). At zero, the local factors of
\(H_N\) are \(1-1/(p-1)^2\) when \(p\nmid N\) and \(p/(p-1)\)
when \(p\mid N\). Their product is \(S\). For
\(\delta=1/\log(3+L)\) the sum of the absolute coefficients of
\(H_N\) weighted by \(d^\delta\) is \((\log(3+L))^{O(1)}\).
To see it, the nonconstant local terms at \(p\nmid N\) have
absolute sum \(O(p^{-2+\delta}/(1-p^{-1+\delta}))\). At \(p\mid N\)
split \(\prod(1-p^{-1+\delta})^{-1}\) at \(p=L\) and use the prime
factor product budget \(\prod_{p\mid N}p\le N\) above it.
Use \(\sum_{j\le x}\mu(j)\log(x/j)/j=1+O_A((\log x)^{-A})\),
from the classical prime number theorem for \(\mu\) and
\((1/\zeta)'(1)=1\) by partial summation. In convolution the
tail past \(N^{z/2}\) is negligible by the weighted bound just
proved. By (P1), \(f_0\) is \(C^1\), has slope \(-1\) near zero
and vanishes on \([\gamma,\infty)\). Hence on \((0,\infty)\),
\(df_0'(z)=-\ind_{0<z<\gamma}\,g''(z)\,dz\) has no atoms, is
supported in a fixed compact subinterval of \((0,1)\), and has total
mass one. Integrating the uniform evaluation against this measure
and using \(f_0(t)=\int H_z(t)\,df_0'(z)\) for \(t\ge0\) gives
\begin{equation}\label{eq:scalar}
   \frac L S\sum_{(d,N)=1}
        \frac{\mu(d) f_0(\log d/L)}{\var(d)}=1+o(1).
\end{equation}
For \(g\), the measure \(dg'\) also has compact support in \((0,1)\)
and has total mass \(g'(1)-g'(0)=0\), giving zero in the same limit.

The ordinary mean of \(Df_0(n)\), normalized by \(L/(SN)\),
is \(1+o(1)\). For the prime source expand the divisor sum and
use ordinary Bombieri--Vinogradov at \(\gamma<1/2\) and
\eqref{eq:scalar}. The terms sharing a prime with \(N\) have
only prime-power sources with base dividing \(N\), hence cost
\(N^{o(1)}\). For the model use \eqref{eq:ordinary} and the
baseline identity, uniformly for \((d,N)=1,\ d\le N^{1-\delta_0}\)
at each fixed \(\delta_0>0\),
\[
 \sum_{n<N,\,d\mid n}b_n=N/\var(d)+O_A((N/d)L^{-A}).
\]
Indeed at primes \(\le w_1\) there is one excluded root on \(n/d\)
except at \(p\mid d\), where there is none. The product times
\(K_{w_1}\) is \((d/\var(d))(1+O(L/w_1))\). Use
Lemma~\ref{lem:local}. At \(d\) not coprime to \(N\) the sum is
zero. This also proves that \(Dg\) has normalized baseline mean
\(o(1)\), including the support to the right of \(1/2\).

For \(n>1\) the affine identity
\(1/2-t=f_0(t)-f_0(1-t)+g(t)\) gives
\(\Lambda(n)/L=Df_0(n)-D[f_0(1-\cdot)](n)+Dg(n)\).
To complement the divisors, restrict initially to \(n>N/L^{40}\)
with \(P^-(n)>N^\rho\). Repeated large prime factors cost
\(O(N^{1-\rho+o(1)})\). On squarefree \(n\), replacing \(d\)
by \(n/d\) in the second divisor sum gives \(\mu(n)Df_0(n)\)
up to at most \(2^{1/\rho}\operatorname{Lip}(f_0)
\,40\log L/L\) per integer. The normalized mass at that floor
is bounded. The range \(n\le N/L^{40}\) has negligible normalized
divisor-weighted mass by the polylogarithmic pointwise bounds and
the first divisor moment. On the small-factor range, write the
profiles as hinge integrals. First subtract the affine part of
\(f_0(1-\cdot)\) at its right end. Its divisor sum is supported
on prime powers, and proper powers and small primes there cost
\(o(1)\) after normalization. The localization in
Hypothesis~\ref{hyp:prof} permits \(\rho\downarrow0\).
The same argument for \(g\), with the floor domination and the
baseline mean just found, gives
\(\sum_j\int D_{\boldsymbol u}g(0)\,d\nu_{j,1}=0\).
Thus each of the integrals of its positive and negative parts
is \({\cal V}(g)/2\). Multiplying either by at most four bounds
the modulus of the normalized \(Dg\) mean by \(2{\cal V}(g)\)
in the limit. The discarded \(n=1\) also costs \(o(1)\).

Opening the surviving signed mean gives
\(\sum_d\mu(d)f_0(\log d/L)A_d\). By \eqref{eq:scalar} its
normalization is \(B_N(a)+(1+o(1))A_1/N\). The bound \(|A_1|\ll N\) follows from the prime number theorem
for the prime row and from Lemma~\ref{lem:lift} for the model.
This proves \eqref{eq:forcing}.

For the prime-free row \(G(a)=O(\sqrt N L^{O(1)})\) and
\(A_1=o(N)\), whence
\(\liminf B_N(a)\ge1-2{\cal V}(g)>0.000585062\).
As \(f_0\) is bounded, the sum of centred absolute errors through
\(N^\gamma\) is \(\gg SN/L\), already at one endpoint. Together
with the dyadic upper bound this gives \(\asymp SN/L\). A positive
fraction of the \(O(L)\) dyads must have size \(\gg SN/L^2\).
For a genuine prime source, Theorem~\ref{th:A}
gives \(A_1=o(N)\) under \(\mathrm{QRH}(7/8)\). Replacing the prime source by \(\Lambda\)
costs \(O(\sqrt N L^{O(1)})\) in this scalar. At fixed common
endpoint the summed replacement over reflected squarefree divisors
costs \(O(N^{1/2+o(1)})\). Uniform \(o(SN/L^2)\) on all the dyads
through \(N^\gamma\) makes \(B_N=o(1)\), since there are \(O(L)\)
dyads. Hence \(\liminf G(a)/(SN)\ge1-2{\cal V}(g)>1/1710\).
More generally it suffices to have
\(\limsup B_N(a)\le b_*<1-0.999414938\), giving limiting lower
proportion at least \(1-2{\cal V}(g)-b_*\).
Only squarefree \(d\), the residue \(N\bmod d\), and one common
endpoint enter this last signed statistic. The complement argument
identifies its contribution on polynomially rough squarefree
values after the small-factor localization. This completes
Theorem~\ref{th:B}(iii).

\paragraph{A remark on Hypothesis~\ref{hyp:prof}.}
C.~Karalis (private communication, 10 December 2026) showed that
(P2) holds for the prime row \(a_n=\Lambda(N-n)\), and that (P3)
holds for the prime row and for the baseline \(b\), hence by
positivity for every row \(0\le a\le4b\). Of
Hypothesis~\ref{hyp:prof} only (P1) is then needed at the cutoff
\(N^\gamma\). A Lean proof of (P1), for a spline supported in
\([1/100,99/100]\), has been posted to the goldbach.tech project
\cite{gbtech}. Karalis also showed the following without (P1). Let
\(\gamma'<1/2\) be fixed and sufficiently close to \(1/2\), and let
\(f=\mu\) or \(f=\lambda\). For the prime row assume that
\(A_{f,1}([1,N))=o(N)\) and that, uniformly on every dyad through
\(N^{\gamma'}\), the sum over squarefree \(d\) coprime to \(N\) of
\(|A_{f,d}([1,N))-A_{f,1}([1,N))/\var(d)|\) is \(o(SN/L^2)\). Then
\(\liminf G(a)/(SN)>0\), with the Bombieri--Vinogradov theorem as the
only distribution input. For the sums of the raw values \(|A_{f,d}([1,N))|\), with \(d=1\) in the first dyad, the assumption on \(A_{f,1}\) can be omitted.
His argument does not determine whether \(\gamma'=\gamma\) is close
enough. We have kept the statement of Hypothesis~\ref{hyp:prof} and
its use in Theorem~\ref{th:B}(iii).

Letin Cervis (private communication, 12 December 2026) independently
showed (P2) for the prime row and an integrated form of (P3) that
suffices for \eqref{eq:forcing}. Cervis also sent an interval-arithmetic
certificate that a spline \(g\) of support radius \(32h\) satisfies
(P1) with \({\cal V}(g)<0.49025\). With \(f_0\) and \(B_N(a)\) formed
from that spline, \eqref{eq:forcing} and \(A_1=o(N)\) give
\(\liminf G(a)/(SN)>0\) for the prime row whenever
\(\limsup B_N(a)<0.0195\).

\paragraph{The conditional theorem of Huang and Li.}
In the notation of \cite[Theorem 1]{hl}, given \(A>0\), assume
\({\rm EH}(N^\vartheta(\log N)^{2A+8})\) and
\({\rm EH}_\mu(N^{1-\vartheta})\) for some \(0<\vartheta<1\).
Their ordinary hypothesis concerns the prime progression sums.
Their twisted hypothesis takes the maximum over reduced source
classes and prefix endpoints for \(\Lambda(n)\mu(N-n)\),
subtracts the signed prefix sum divided by \(\var(q)\), and
requires arbitrary logarithmic precision in the sum over all
moduli through the stated level. Under these hypotheses their
theorem gives
\[
 \widetilde r(N)\ \ge\ S(1-\mathcal A(N))N+O_{A,\vartheta}(NL^{-A}),
 \quad
 \mathcal A(N)=\prod_{\substack{p>2\\p\nmid N}}
                    \left(1-\frac1{p(p-1)}\right),
\]
and the equivalence of \(\widetilde r(N)\sim SN\) and
\(\sum_{n<N}\Lambda(n)\mu(N-n)=o(N)\) for even \(N\).
Here \(\widetilde r(N)=\sum_{n<N}\Lambda(n)\Lambda(N-n)\).
Their Corollary 1 states, in particular, the sufficiency of
\({\rm EH}_\mu(N^{\vartheta'})\) for some \(\vartheta'>1/2\)
for binary Goldbach at all sufficiently large even integers.

Cantarini formulates a diagonal hypothesis at \(n<N\) in the single
class \(n\equiv N\bmod k\), for both \(\mu\) and \(\mu\log\),
and states the corresponding Huang--Li conclusion assuming also
diagonal prime distribution \cite[Conjecture 6 and Theorem 7]{cantarini}.
Moya uses the same class at \(y_k=N-\alpha k\), with a
\(\log(2k)\) weight for the M\"obius discrepancy and a companion
\(\mu\log\) discrepancy, and deduces this condition from
\({\rm EH}_\mu(N^{1-\vartheta})\) at \(\alpha=N^\vartheta\)
\cite[Definition 5.1 and Theorem 5.2]{moya}.

More explicitly, let \(\Delta_0(N;k,y)\) denote the centred
\(\Lambda(n)\mu(N-n)\) discrepancy at \(n<y,\ n\equiv N\bmod k\).
For \(q_k=1\), the first centred form of \eqref{eq:J} gives
\[
 \sum_{k\in\Dcal}|\Delta_0(N;k,y_k)|
  \ll NL^{-c}\sum_{k\in\Dcal}\frac{1}{\var(k)}+NL^{-A}
\]
on every subset of squarefree \(k\le N^\theta\) coprime to \(N\),
for \(1\le y_k\le N\) chosen independently. This compares the
unweighted M\"obius discrepancies in the two formulations.
Indeed \(n<y_k\) corresponds to \(p\le\lceil y_k\rceil-1\),
including at \(y_k=N\). In the raw sums the replacement of the
prime log weights by \(\Lambda\) costs at most
\(\sum_{r^j<N,\,j\ge2}(\log r)\tau(N-r^j)\ll N^{1/2+o(1)}\)
over prime bases \(r\). The cost in the subtracted means is
\(O(\sqrt N L^{O(1)}\sum_{k\le N^\theta}1/\var(k))\).
Both errors fit in \(NL^{-A}\).

For comparison, \eqref{eq:J} gives \(O(NL^{-c})\) on each
dyad. Summing over \(O(L)\) dyads and applying the normalization
in \eqref{eq:BN} gives \(O(L^{2-c}/S)\) by absolute values.
The one-sided comparison \eqref{eq:forcing} requires control
of this signed statistic at constant size.

\section{The gap at a single \texorpdfstring{\(N\)}{N}}\label{sec:singleN}
Alsetri and Shao construct, for each \(\varepsilon>0\), a set \(A\)
of primes of relative lower density greater than \(1-\varepsilon\)
for which \(A+A\) misses a positive proportion of the even integers
\cite[Theorem~1.1]{alsetri}.
They also prove almost-all representation when the infimum of the
relative lower densities over the reduced residue classes exceeds
\(1/2\) \cite[Theorem~1.2]{alsetri}.
Relative lower density at least \(1/2\) in every fixed reduced class
already suffices for this almost-all conclusion
(see \href{https://hexagonmath.org/2612.00171v1}{Hexagon 2612.00171v1},
Theorem~1 at \(l=0\), and the references there).
At a prescribed even \(N\), deleting all primes \(p<N\) with \(N-p\)
prime removes every representation at a cost of \(O(SN/L^2)=o(\pi(N))\)
primes \cite[Theorem~1.2]{lichtsieve}.

Let \(E(X)\) count the even integers in \([4,X]\) that are not sums
of two primes.
Under GRH for Dirichlet \(L\)-functions, including \(\zeta\),
Goldston obtained \(E(X)\ll\sqrt X(\log X)^4\)
\cite[p.~122, following Corollary~3.1]{goldston}.
Under the same hypothesis,
\(E(X)\ll_\beta\sqrt X\exp(-(\log X)^\beta)\) for each fixed
\(\beta<1/4\)
(\href{https://hexagonmath.org/2611.01316v1}{Hexagon 2611.01316v1},
Theorem~1).
Either bound allows a prescribed \(N\) to be exceptional.

The paragraph on Huang and Li in \S9.2 gives their Goldbach criterion
at a twisted level above \(1/2\) \cite[Corollary~1]{hl}.

For fixed \(0<\omega_D\le1/2\), Gou, Wang and Xu's hypothesis
on ratios of primitive Dirichlet \(L\)-functions,
\({\rm RC}_D(\omega_D)\), requires constants \(\eta_0>0\) and \(B\ge0\)
such that for each fixed \(0<\eta<\eta_0\) and every \(\varepsilon>0\),
\[
 \sum_{\chi\bmod q}^{*}
 \frac{L(a,\chi)L(b,\overline\chi)}{L(s,\chi)L(t,\overline\chi)}
 =\mathcal M_q+O_{\eta,\varepsilon}
       \bigl(q^{1-\omega_D+\varepsilon}(1+T)^B\bigr)
\]
uniformly for every conductor \(q>1\), including composite \(q\),
with \(\Re a=\Re b=1/2\), \(\Re s=\Re t=1/2+\eta\) and
\(T=\max_{z\in\{a,b,s,t\}}|\Im z|\le100\log(2q)\)
\cite[Hypothesis~1.1]{gwx}.
The star sums over primitive characters of both parities and
\(\mathcal M_q\) comprises the diagonal and functional-equation
terms in \cite[(3.2)]{gwx}.
With Dirichlet GRH this gives
\(\sum_{m+n=N}\Lambda(m)\Lambda(n)=SN+O_\varepsilon
(N^{1-\omega_D+\varepsilon})\) for every even \(N\)
\cite[Theorem~1.1]{gwx}.

Theorem~D of \cite{side} assumes \(\mathrm{QRH}(\theta)\) for fixed
\(\theta<1\), meaning that every Dirichlet \(L\)-function, including
\(\zeta\), is zero-free in \(\Re s>\theta\).
It also assumes Hypothesis \(\mathrm{RE}(\mathfrak B_{\rm wide},\theta)\)
and uses the classical estimates of \S2.4 and Proposition~2.2 of that
paper. The latter quotes the form of Vaughan's identity on sifted integers
from L\"u, Wang and Wu \cite[v1, Proposition~2.1]{lww}.
In \cite[(2)]{side}, \(\mathcal E'_N(Q)\) sums over \(1\le d<Q\),
\((d,N)=1\), the maximum for \(0\le y\le N\) of the absolute
difference between
\(\sum_{1\le n<N,\,n\le y,\,n\equiv N\bmod d}\Lambda(n)\) and
\(\frac{dN}{\var(d)\var(N)}
 \#\{k\ge1:1\le N-kd\le y,\ (k,N)=1\}\).
Under the assumptions of Theorem~D, for fixed \(0<a<1/5\) and with
the bands chosen after \(a\), its Corollary~D.1 gives the weighted
Goldbach asymptotic if
\(\mathcal E'_N(Ne^{-L^a/2})\ll NL^{-1-\varepsilon}\) for some
fixed \(\varepsilon>0\) and all sufficiently large even \(N\).
In Theorem~D(i), Hypothesis \(\mathrm{RE}\) supplies cancellation in the
truncated von Mangoldt sum over prime complements.

Under \(\mathrm{QRH}(7/8)\), Corollary~\ref{cor:par}
gives the proportion \(1/2+O_{c,t}(L^{-c})\) with \(\Omega(N-p)\) odd
among primes \(p<N\) with \(N-p\) squarefree and \(P^-(N-p)>\exp(L^t)\),
for \(0\le t<1/2\) and \(0<c<1/2-t\).
On \(N/2\le n<N\), the test \(P^-(n)>\sqrt N\) singles out exactly
the primes for \(N>4\).

For nonnegative prime-free sequences matching the ordinary divisor
data of the integers through \(x^{1/2}\) and the M\"obius-twisted data through
\(x^{1/2-h}\), the infimum pointwise cap is
\(C_*(h)=h^{-1+o(1)}\) as \(h\downarrow0\), with the same law
relative to the presieved Goldbach baseline
(\href{https://hexagonmath.org/2611.01251v1}{Hexagon 2611.01251v1},
Theorem~1).
For fixed \(0<\nu<1/30\) and \(0\le\alpha<4/15\), there are
bounded prime-free sequences with Type~I at level \(1/2\), Type~II
on \(1<\ell\le x^\nu\), and Hooley's averaged parity condition
through \(x^\alpha\) in the Ford--Maynard setting
\cite[Theorem~A]{hooley}.

For the prime row \(a_n=\Lambda(N-n)\), assume the cap-four comparison
of Hypothesis~\ref{hyp:prof}, ordinary prime distribution and \(A_1=o(N)\).
Then Theorem~\ref{th:B}(iii) and \eqref{eq:forcing} give
\(\liminf G(a)/(SN)>0\) if \(\limsup B_N(a)<0.000585062\).
Only squarefree divisors and one common endpoint enter \(B_N(a)\)
in \eqref{eq:BN}.
A uniform bound \(o(SN/L^2)\) for the centred M\"obius errors on the
dyads through \(N^{1/2-1/10000}\) would give \(B_N(a)=o(1)\).
For the prime row the input \(A_1=o(N)\) follows from the bounds
for \(\sum_{p<N}\mu(N-p)\) stated under a zero-free half-plane alone
\cite[Theorem~1.6]{kc}, \cite[Theorem~1.3]{vv} and with the
half-plane \(\Re s>7/8\) as the only zero input
\cite[Theorem~2]{linqrc}, since \(\sum_{p<N}(L-\log p)\ll N/L\) and
the prime powers \(p^j<N\) with \(j\ge2\) contribute \(O(\sqrt N L)\).

The statements collected in this section measure the gap at a single
\(N\) and are not offered as routes to closing it.


\begin{thebibliography}{99}
\bibitem{alpoge}
L.~Alp\"oge, \href{https://alpo.ge/remark.pdf}{Untitled note},
20 November 2026, 4 pp.
\bibitem{alsetri}
A.~Alsetri and X.~Shao, \href{https://doi.org/10.4064/aa240615-19-9}
{Density versions of the binary Goldbach problem}, \emph{Acta Arith.}
\textbf{218} (2025), 285--295,
\href{https://arxiv.org/abs/2405.18576v2}{arXiv:2405.18576v2}.
\bibitem{hooley}
W.~Aquila, \emph{Hooley's twisted cancellation below level \(4/15\)
does not force primes}, \href{https://hexagonmath.org/2611.00798v1}
{Hexagon 2611.00798v1} (2026).
\bibitem{side}
W.~Aquila, \emph{Conditional results at \(N-p\): higher divisor sums,
band-prime cofactors, and a conditional reduction},
\href{https://hexagonmath.org/2611.00959v1}{Hexagon 2611.00959v1}
(2026).
\bibitem{bbmain}
J.~Bansemer and D.~Breyer, \emph{Multiplicative functions on shifted
primes under a bilinear hypothesis}, Zenodo, 8 December 2026,
\href{https://doi.org/10.5281/zenodo.24986033}{doi:10.5281/zenodo.24986033}.
\bibitem{bbshift}
J.~Bansemer and D.~Breyer, \emph{Shifted primes: further consequences
of a bilinear hypothesis}, Zenodo, 8 December 2026,
\href{https://doi.org/10.5281/zenodo.24986379}{doi:10.5281/zenodo.24986379}.
\bibitem{bombieri}
E.~Bombieri, \href{https://media.accademiaxl.it/memorie/S5-VI-II-1975-1976/Bombieri243-269.pdf}
{The asymptotic sieve}, \emph{Rend. Accad. Naz. XL} (5)
\textbf{I--II} (1975/76), 243--269.
\bibitem{bfi}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec,
\href{https://doi.org/10.1007/BF02399204}
{Primes in arithmetic progressions to large moduli},
\emph{Acta Math.} \textbf{156} (1986), 203--251.
\bibitem{cantarini}
M.~Cantarini, \emph{Averages of diagonal Elliott--Halberstam problem
twisted by M\"obius function with Sobolev and H\"older--Zygmund
weights}, \href{https://arxiv.org/abs/2607.09110v1}
{arXiv:2607.09110v1} (2026).
\bibitem{ford}
K.~Ford, \href{https://ford126.web.illinois.edu/wwwpapers/asymsieve.pdf}
{On Bombieri's asymptotic sieve}, \emph{Trans. Amer. Math. Soc.}
\textbf{357} (2005), 1663--1674.
\bibitem{fm}
K.~Ford and J.~Maynard, \emph{On the theory of prime producing sieves},
\href{https://arxiv.org/abs/2407.14368}{arXiv:2407.14368} (2024).
\bibitem{vv}
Goldbach Research Group, \emph{Single-point binary Goldbach--Chowla
correlations: unconditional bounds at powers of two, quasi-RH bounds
for all even integers, and the Landau--Siegel barrier}, 4 December
2026, repository \texttt{Visio-Vanitas/goldbach-chowla},
\href{https://github.com/Visio-Vanitas/goldbach-chowla/blob/963361c85a9920abcf38ea93133ed7d69a134bfa/paper/main.pdf}
{\texttt{paper/main.pdf} at commit \texttt{963361c8}}.
\bibitem{gbtech}
goldbach.tech, task L-goldbach-alpoge-aquila-odd-quadratic-spline-cap-four-variation,
Lean proof in the repository \texttt{CGandGameEngineLearner/goldbach-proofs}, commit \texttt{63a7753c},
10~December 2026,
\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/commit/63a7753c75788ae7c93568899f5429bff5c89b75}{github.com/CGandGameEngineLearner/goldbach-proofs}.
\bibitem{goldston}
D.~A.~Goldston, \href{https://web.archive.org/web/20130908141844id_/http://www.math.sjsu.edu/~goldston/article19.PDF}
{On Hardy and Littlewood's contribution to the Goldbach conjecture},
\emph{Proceedings of the Amalfi Conference on Analytic Number Theory}
(Maiori, 1989), Universit\`a di Salerno, 1992, 115--155.
\bibitem{gwx}
H.~Gou, V.~Y.~Wang and M.~W.~Xu, \emph{Landau's problems through
ratios of \(L\)-functions},
\href{https://arxiv.org/abs/2611.18825v1}{arXiv:2611.18825v1}.
\bibitem{guo}
J.~Guo, \emph{The M\"obius function at \(N-p\)}, v2, 23 October
2026, 65 pp., \href{https://archive.softwareheritage.org/swh:1:rev:41956ce2ad80d301a0fa8929b518603be4881196/}
{Software Heritage revision} \texttt{41956ce2ad80}\allowbreak
\texttt{d301a0fa8929}\allowbreak\texttt{b518603be4881196},
\href{https://archive.softwareheritage.org/swh:1:cnt:481af3a5d4f923850ed07848b931c23106512d8b/}
{archived PDF}. Equation and section numbers refer to that PDF.
\bibitem{hl}
J.-J.~Huang and H.~Li, \emph{On the connection between the Goldbach
conjecture and the Elliott--Halberstam conjecture},
\href{https://arxiv.org/abs/2005.03811v2}{arXiv:2005.03811v2}.
\bibitem{kcb}
C.~Karalis and R.~Cleveland, \emph{A bilinear estimate at a Goldbach
target: two primes and a small multiplier}, Zenodo, version~4,
7 December 2026,
\href{https://doi.org/10.5281/zenodo.24915629}{doi:10.5281/zenodo.24915629}.
Proposition, lemma, definition and equation numbers refer to that
version.
\bibitem{kc}
C.~Karalis and R.~Cleveland, \emph{The number of prime factors of
\(N-p\) and of \(p+2\)}, Zenodo, version 4, 7 December 2026,
\href{https://doi.org/10.5281/zenodo.24925633}{doi:10.5281/zenodo.24925633}.
Theorem numbers refer to that version.
\bibitem{kouk}
D.~Koukoulopoulos, \emph{The Distribution of Prime Numbers},
Graduate Studies in Mathematics \textbf{203}, American
Mathematical Society, 2019,
\href{https://doi.org/10.1090/gsm/203}{doi:10.1090/gsm/203}.
\bibitem{lichtsieve}
J.~Duker Lichtman, \emph{Primes in arithmetic progressions to large
moduli, and Goldbach beyond the square-root barrier},
with an appendix by Sary Drappeau and Jared Duker Lichtman,
\href{https://arxiv.org/abs/2309.08522v1}{arXiv:2309.08522v1}.
\bibitem{lichtman}
J.~Duker Lichtman, \emph{Improved bounds for the binary Chowla
conjecture}, \href{https://arxiv.org/abs/2611.28392v1}
{arXiv:2611.28392v1} (2026).
\bibitem{linrough}
K.~Lin, \emph{Quantitative reflected binary Chowla, prime--M\"obius
correlations, and rough parity}, Zenodo, 2026,
\href{https://doi.org/10.5281/zenodo.24635814}{doi:10.5281/zenodo.24635814}.
\bibitem{linlocal}
K.~Lin, \emph{Sharp M\"obius boxes and localized rough-prime parity
under GRH}, Zenodo, 2026,
\href{https://doi.org/10.5281/zenodo.24645305}{doi:10.5281/zenodo.24645305}.
\bibitem{linqrc}
K.~Lin, \emph{Quantitative reflected Chowla}, Zenodo, 2026,
\href{https://doi.org/10.5281/zenodo.24868587}{doi:10.5281/zenodo.24868587},
\href{https://github.com/longinuslkr-collab/farey-goldbach-grh/tree/v10.0.0-route-p}
{release \texttt{v10.0.0-route-p}} of the repository
\texttt{longinuslkr-collab/farey-goldbach-grh}.
\bibitem{lww}
G.~L\"u, Z.~Wang and J.~Wu, \emph{On the Hardy--Littlewood--Chowla
conjecture}, 14 October 2026,
\href{https://arxiv.org/abs/2610.20242v1}{arXiv:2610.20242v1}.
Section, equation and appendix references are to version 1 unless specified.
\href{https://arxiv.org/abs/2610.20242v2}{Version 2},
19 November 2026, reorganizes Section 4 and restates the
primitive-vector count in Appendix A.
\bibitem{moya}
R.~Moya, \emph{A moving-cut correction to the Huang--Li conditional
Goldbach argument: consequences for diagonal M\"obius-twisted
Elliott--Halberstam hypotheses},
\href{https://zenodo.org/records/21939906}{Zenodo 21939906} (2026).
\bibitem{qrh}
OpenAI, \emph{The Quasi-Riemann Hypothesis: A Zero-Free Half-Plane
\(\Re s>7/8\)}, preprint, 30 September 2026, 199 pp., Theorem 1.1.
Repository \texttt{openai/math},
\href{https://raw.githubusercontent.com/openai/math/adc7f124/preprints/The-Quasi-Riemann-Hypothesis-September-30-2026/paper.pdf}
{PDF at revision \texttt{adc7f124}}.
\bibitem{selberg}
A.~Selberg, The general sieve-method and its place in prime number
theory, \emph{Proceedings of the International Congress of
Mathematicians} (Cambridge, Mass., 1950), vol.~1,
American Mathematical Society, 1952, 286--292.
\end{thebibliography}
\end{document}